\documentclass[11pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,left=.87in,right=.87in,top=.93in,bottom=.92in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{13,70,88}
\definecolor{link}{RGB}{7,83,105}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={David Ganz},pdftitle={PSPACE-Hardness of Complex Border Waring Rank for Sparse Polynomials},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks
\begin{document}
\thispagestyle{plain}

\begin{center}
{\LARGE\bfseries\color{ink} PSPACE-Hardness of Complex Border\\[4pt]
Waring Rank for Sparse Polynomials\par}
\medskip
{\large David Ganz\par}
\end{center}

\begin{abstract}
Deciding whether a sparse homogeneous polynomial over the complex numbers is a limit of sums of at most $r$ powers of linear forms is PSPACE-hard. The degree varies and is given in unary. The threshold is binary. The forms are absolutely irreducible, every listed coefficient is one, and the only possible ranks are $r$ and $r+2$. On these instances the middle catalecticant gives the exact answer even if symmetry is dropped. The decision problem is PSPACE-complete under this equality promise. We construct a finite algebra whose length records acceptance and exhibit a smoothing with exactly that many points. A square-zero extension converts the length into a rank without expanding a multiplication table. A single rank can encode any output of polynomial bit length computable in polynomial space. Changing the sign of one coefficient already gives a PSPACE-complete rank comparison under the promise. Every grouped tensor power has a unique minimum spanning scheme even with independent slots, and its actual tensor rank strictly exceeds its border rank.
\end{abstract}

\section{Introduction}

A polynomial with a short list of terms can have a very large
space of derivatives. Its middle catalecticant can therefore be
expensive to write down. But even if we knew its rank, in general
we would have only a lower bound on the number of powers needed
in a limit. We construct forms for which both difficulties can
be understood separately. The matrix contains the answer to a
polynomial-space computation. The geometry guarantees that its
rank is the answer to the decomposition problem.

Write $\underline R_{\rm sym}(P)$ for the least $r$ such that
a degree $d$ form $P$ is in the complex Zariski closure of
\[
 \left\{\ell_1^d+\cdots+\ell_r^d\mid \ell_i\text{ linear}\right\}.
\]
The corresponding ordinary border rank $\underline R(T(P))$
allows a separate linear form in every tensor slot. Write $m(P)$
for the rank of the middle matrix in even degree. We specify the
coordinates of this matrix in Section~\ref{sec:models}.

\begin{theorem}[Main result]\label{in:main}
Let $L$ be any language in $\mathsf{PSPACE}$. In deterministic
polynomial time, from a string $\xi$ one can produce a sparse
homogeneous polynomial $P$ and a binary integer $r$ such that
\[
 \underline R_{\rm sym}(P)=\underline R(T(P))=m(P)
 =\begin{cases}
 r&\xi\in L,\\
 r+2&\xi\notin L.
 \end{cases}
\]
All listed coefficients are one. The polynomial is absolutely
irreducible. Its even degree is polynomially bounded and may be
printed in unary. One may take $r=2^t-1$ for a polynomially
bounded $t$.
\end{theorem}

The reduction without the last normalization is proved in
Theorem~\ref{cost:main}. The normalization follows from
Corollary~\ref{cost:dyadic}, or by taking the first of the
two forms in Theorem~\ref{cost:sign} with acceptance giving
the rank drop. On the promise that the border rank equals the
middle rank the threshold test is complete for $\mathsf{PSPACE}$.
The promise does not supply the rank of the middle matrix.

\subsection{What the reduction prints}

There is a simple description of every monomial that has to be
printed. Start with a list $g_1,\ldots,g_l$ of homogeneous
monomials and binomials, where homogeneity is required separately
for each entry. Write $g_\nu^{\rm list}$ for the ordinary
polynomial with the same coefficient list as the functional
$g_\nu$. Introduce a separate variable $W_\nu$ per entry, a
homogenizing variable $Z$ and a final variable $U$. Print
\begin{equation}\label{in:print}
 P=U^d+\sum_{\nu=1}^l Z^{d-1-\deg g_\nu}W_\nu
                          g_\nu^{\rm list}(X).
\end{equation}
Here $X$ includes all the original letters, also those indexing
machine controls. In the one-bit reduction with $m$ tape cells
the largest list degree is $2m$ and $d=4m+2$ suffices. Each
label occurs in at most two terms. Except for $Z,U$ all individual
exponents are at most two.

Even the last summand added to secure irreducibility has an exact
price. A single isolated power costs one because a flattening
already accounts for the entire preceding border rank. In the
opposite direction, omitting the isolated power leaves a large
common homogenizing factor. The two cases have almost the same
rank but give very different hypersurfaces.

\subsection{How one bit enters the rank}

For a small example of the linear mechanism, put a basis vector
$e_v$ at each vertex of a path $s,a,t$. The sum of the vectors
$e_s+e_a$ and $-(e_a+e_t)$ is $e_s-e_t$. Consequently after
introducing a new vertex $r$ the two additions $e_s+e_r$ and
$e_r+e_t$ contribute only one dimension. If $t$ is in a different
tree they contribute two. Replacing the second addition by
$e_r-e_t$ restores two dimensions on the even path over
$\mathbb C$. We use this elementary calculation in an exponentially
large forest. Only the short description of the forest appears
in the input polynomial.

There are three difficulties in turning this observation into a
border rank calculation.

\begin{enumerate}
\item A local transition acts on every assignment to the cells
it does not inspect. Hence a single bad cycle on a malformed
configuration can corrupt the count. Lemma~\ref{gr:forest} deals
with every tape and every intermediate control. The transition
vectors at the desired degree are only part of the derivative
space. Proposition~\ref{gr:basis} counts the rest as well.
\item A linear space closed under contraction defines a finite
algebra. To certify a border rank upper bound we need a moving
set of points of exactly its length. A general contraction space
offers no such guarantee. Theorem~\ref{thm:sg-one} builds the
points together with the computation. A cell with the extra
node $(\tau^2,\tau^2)$ performs two jobs. It supplies a bit flip
at one order and the sum of the two pure square coefficients at
another. We count both costs before taking a limit.
\item A list of functionals is not a single form. Combining the
list with labels doubles the length in a controlled way. The
two halves pair perfectly. Theorem~\ref{rk:pair} then places the
whole pairing on both sides of one flattening. The same labels
absorb the multinomial factors required by ordinary polynomial
coordinates.
\end{enumerate}

In particular, none of the transitions from a machine to a
polynomial involves solving the original problem. An accepting
path may have exponential length. The numerical background
dimension is computed using only the tape width and counts of
controls and rules. Section~\ref{sec:sg-calculation} proves
existence of the required limits without requiring a reduction
algorithm to find a basis of the exponentially large space.

\subsection{What else can be read from the same construction}

Theorem~\ref{cost:word} replaces acceptance by an integer $w$
of polynomial bit length computed in polynomial space. The common
rank becomes $2^t+1+2w$ with a known $t$ above the output range.
The point is that the bits of $w$ occupy prescribed positions.
The low constant bit and the high marker do not interfere with
them. In a different normalization even the number of binary
digits distinguishes acceptance. Theorem~\ref{cost:sign} holds
the support fixed across a pair and changes just one sign.

The geometry also records more than a number. We determine the
only minimum finite scheme whose span contains the tensor. It
continues to be unique if the $d$ factors may vary independently,
and remains so in every grouped power
(Theorem~\ref{un:unique}). This gives a concrete distinction
between actual rank and border rank at every finite power.
Proposition~\ref{un:quant} bounds the overhead of exact
decomposition by interpolation along the constructed family.

The final sections separate three parameters that can easily be
confused. The homogeneous degree grows. The degree in each of
many groups can be fixed at four in a different model. The
number of groups then grows. None of these results gives
hardness for ordinary homogeneous cubics or for a unary rank
threshold.

\begingroup
\small
\tableofcontents
\endgroup

\section{Models, prior work and a small example}\label{sec:models}

\subsection{Three coordinate systems}

Let $E$ be the space of inputs to a multilinear form. A tensor
in $(E^*)^{\otimes d}$ has an entry for each word of length $d$
on a basis of $E$. A symmetric tensor is constant on words of the
same multiplicity vector $\alpha$. We can store just the nonzero
values $t_\alpha$. In characteristic zero a third description
uses the ordinary polynomial on the diagonal, with coefficients
$a_\alpha$. Thus
\[
 T_{i_1\ldots i_d}=t_{\alpha(i_1,\ldots,i_d)},\qquad
 a_\alpha=\binom d\alpha t_\alpha,\qquad
 \binom d\alpha=\frac{d!}{\alpha_1!\cdots\alpha_n!}.
\]
Throughout the main hardness result the input stores the
$a_\alpha$. In the extension to arbitrary characteristic the
input stores the $t_\alpha$. One cannot switch the conventions
in small characteristic. For example the symmetric binary tensor
of order two with both off-diagonal entries one and both diagonal
entries zero has zero diagonal polynomial in characteristic two.

A flattening separates a set of slots from its complement and
uses words on the two sets as row and column indices. For
symmetric tensors one may instead take multiplicity vectors
$\beta,\gamma$ of the specified sizes. The resulting matrix
\[
 M_a(T)_{\beta,\gamma}=t_{\beta+\gamma},\qquad
 |\beta|=a,\quad |\gamma|=d-a,
\]
has the same rank. In characteristic zero it is a catalecticant.
For instance the coefficient of $X^\gamma$ in
$\partial^\beta P$ is
\[
 a_{\beta+\gamma}\frac{(\beta+\gamma)!}{\gamma!}
 =\frac{d!}{\gamma!}t_{\beta+\gamma},
\]
with vector factorials denoting products. Thus $m(P)$ at $a=d/2$
is the dimension of the span of all order $d/2$ partial
derivatives. There is no sum over derivative orders in this
formula.

A simple tensor is a product of linear forms in disjoint slots.
A symmetric summand is a scalar times $\ell^{\otimes d}$. The
respective actual ranks count summands, and the border tests use
the Zariski closures of the corresponding sets of sums. For
complex tensors the Euclidean closures give the same sets. Indeed
the sets of sums are constructible by the constructible image
theorem, hence contain a dense open subset on each component
of their closures. A nonempty Zariski open subset of an irreducible
complex variety is Euclidean dense there. We only need the
elementary direction from a convergent family to membership in
the algebraic closure for our explicit upper bounds.
The inequalities
\[
 \operatorname{rank} M_a(T)\le\underline R(T)
                     \le\underline R_{\rm sym}(T)
\]
follow from minors and inclusion. Equalities between these
three numbers are conclusions for specified tensors, or promises
in specified decision problems.

\subsection{A calculation in degree four}

Consider
\[
 P=Z^2WX+U^4.
\]
Take the single functional $g=X$, so the coefficient of $x$
is extracted on the one-variable polynomial ring. Its contractions
are spanned by $X$ and $1$. Giving it a label yields $WX$ and
the algebra $k[w,x]/(w^2,x^2)$. Its four basis monomials are
$1,w,x,wx$. Taking the coefficient of $wx$ after multiplication
pairs the first with the last and the second with the third.

In the middle matrix of $P$ choose the indices
$Z^2,ZW,ZX,WX,U^2$, where we write the indexing monomials
instead of their exponent vectors. The first four give the
anti-identity times $1/12$ and the last gives a separate one.
All other rows are zero. For the matching upper bound consider
\[
 U^4+
 \frac{(Z+\tau W+\tau X)^4-(Z+\tau W)^4
                  -(Z+\tau X)^4+Z^4}{12\tau^2}.
\]
At $\tau\ne0$ this is a weighted sum of five fourth powers.
Every surviving term of the numerator contains $W$ and $X$,
and its degree-two coefficient in $\tau$ is $12Z^2WX$.
Hence both border ranks are five. The four moving points on the
affine two-letter chart limit to the scheme with equations
$w^2=x^2=0$, as one sees by specializing
$w(w-\tau)=x(x-\tau)=0$ with the four free basis monomials above.
The isolated point stays separate. Theorem~\ref{un:unique}
shows that no different scheme of length five explains this
tensor. In particular the limit cannot be replaced by five
actual summands, even with independent factors.

In the reduction, a naive finite difference per monomial would
count each term separately. Overlapping derivatives would then
be paid for many times. The computational bit is precisely a
dependence in a space shared among terms. The point construction
in Sections~\ref{sec:sg-splitting} and~\ref{sec:sg-calculation}
preserves the saving from that dependence.

\subsection{Relation to previous results}

\paragraph{Sparse derivative spaces.}
Garc\'ia-Marco, Koiran, Pecatte and Thomass\'e \cite{GKM}
studied the complexity of partial derivative dimensions,
including counting hardness for sparse input. Huang's public
proof \cite{Huang} gives a polynomial-space algorithm and a
polynomial-space hardness construction. We use the paired tape
literals and transition sums from that work and give the
machine construction and dimension calculation in full.
The requirement here is stronger than counting derivatives.
We need a single homogeneous form with a prescribed middle
rank, and we have to realize that many powers in a limit.
In particular a procedure that preserves the dimension but
changes the smoothability of the finite scheme would be
insufficient. The upper bound on the promised problem uses the
same broad space-saving principle as in \cite{Huang}, namely
evaluation of a parallel matrix calculation by recomputation.

\paragraph{Complexity of tensor decompositions.}
The field and the mode of input matter in exact tensor rank
\cite{Shitov,SS}. Exact rank asks for an actual decomposition.
Theorem~\ref{un:unique} explains concretely why hardness of
that question does not by itself settle our problem. Earlier
work on complex tensor border rank \cite{G1,G2} concerns
ordinary tensor decompositions and includes a constant-factor
hardness result. The separate smooth hypersurface construction
in \cite[Section~10]{G5} studies ordinary border rank on
symmetric inputs of fixed odd degree. Symmetry of the input
alone does not require symmetry of the summands. Here we force
the two border ranks to agree, allow the degree to grow, and
obtain an additive gap of two at an exponentially large scale.
The result gives no constant-factor approximation hardness by
itself. Absolute irreducibility also differs from smoothness.
For example at the point with just one label nonzero the forms
in \eqref{in:print} for the machine construction have zero
gradient.

\paragraph{Schemes and algebras.}
The inverse-system viewpoint goes back to Macaulay
\cite{Macaulay}. Power sums, apolarity and determinantal loci
are developed in \cite{IK}. The relationship between high
Veronese degree, catalecticants, smoothability and schemes is
studied in \cite{BB,BJ,BK,BR}. Flavi, Jelisiejew and Micha{\l}ek
\cite{FJM} study twisted powers and symmetric powers of
algebras. The powers in our uniqueness result group corresponding
tensor slots. Their schemes are Cartesian products followed by
Segre embeddings. No quotient by the permutation group is taken.

The connection between degeneration of tensors and degeneration
of algebra laws is central in \cite{BL}. For minimal border rank
and commuting matrices see \cite{JLP,G3}. The idealization in
Section~\ref{sec:assemble} is classical \cite{Fossum} and is
also relevant in \cite[Section~9]{G3}. Smoothability as a
decision problem in its own right is studied in \cite{G4}.
Here both answers of the decision problem use smoothable
algebras. What varies is the length, encoded by a short list
rather than a full algebra law. We give an independent proof
of each algebraic implication needed below.

\paragraph{Removing limits.}
Approximate algorithms and interpolation have a long history
\cite{Bini}. See \cite{DG,Shp} for bounds relating Waring rank
and border Waring rank and \cite{CH} for asymptotic tensor rank.
Our bound on finite powers uses the degree of a particular
one-parameter decomposition. It complements the general
argument of Theorem~\ref{cost:powers}, whose overhead depends
on ambient dimension. The lower bound on actual rank uses
multilinear complexity of associative algebras \cite{BMS}.

\paragraph{Complexity conventions.}
We use deterministic polynomial space and polynomial-time
many-one reductions for languages \cite{AB}. For a promise
problem the reduction sends all source inputs into the promise,
and correctness of the decision procedure is required only
there. The sparse list is explicit. It is the flattening, the
algebra and the possible decomposition that can be exponentially
large. In particular the complexity claim cannot be transferred
to a model that charges the full expanded tensor as input by
simply changing the description of the algorithm.

\section{Turning a space bound into a forest}\label{gr:machine}

The reduction requires a large family of vectors with three
properties. Their span must have an exactly calculable background
dimension. Two further vectors must then change that dimension by
either one or two, according to a computation. Finally the vectors
must occur in a space of functionals that can be realized by limits
of evaluations at distinct points. We develop the first two properties
here and arrange the particular shapes of vectors required for the
third.

Our starting point is the representation of a tape by pairs of
literals and of a transition by two monomials in Huang
\cite[Section~3]{Huang}. Two features of the problem determine the
version used below. To count the dimension, one must understand
configurations which can never be reached from the designated start.
To realize a geometric limit, it is useful to make every transition
change either the tape or the control, but never both in a single
step. These requirements concern the whole transition system. A
correct simulation on the intended run alone would leave both issues
open.

\subsection{The two local moves}

Fix a deterministic polynomial-space decision procedure. For a
binary input $\xi$ write $\chi=\chi(\xi)\in\{0,1\}$ for its
acceptance bit. We will construct a finite set of controls and
$m\ge 2$ binary cells. The size $m$ can grow polynomially with
$|\xi|$. A configuration consists of a control $u$ and a full
tape $\omega\in\{0,1\}^m$. We abbreviate it to $(u,\omega)$.
For now every bit pattern is allowed. A rule specifies a source
control, a cell $i$, a required bit $b$ there, a replacement bit
and a target control. It leaves every other bit unchanged. Thus a
single rule represents $2^{m-1}$ different directed edges.

The two final types of rules are the following.
\begin{enumerate}
\item A \emph{horizontal} rule requires $\omega_i=b$ and changes
the control from $u$ to $u'\ne u$ without changing any bit.
\item A \emph{vertical} rule has its own control $h$ and requires
$\omega_i=b$. It flips this bit, leaving the control $h$ unchanged.
No other vertical rule uses $h$.
\end{enumerate}
At a control with a vertical rule there will also be a horizontal
exit, enabled by the opposite bit.

Call $0^m$ the blank tape. There are three distinct distinguished
controls $s,t,r$. The acceptance test will involve only their
blank configurations. The control $r$ is isolated from all rules.
The term \emph{forest} will refer to the undirected graph obtained
by forgetting directions but retaining one edge for each rule
application. In particular, if parallel edges occurred, they could
not just be discarded.

\begin{lemma}[Uniform forest]\label{gr:forest}
For the fixed decision procedure there is a deterministic logspace
transducer which, on input $\xi$, gives a polynomial-size list of
controls and rules of the two types just described with the
following properties.
\begin{enumerate}
\item At every configuration there is at most one applicable rule.
Every directed execution ends after finitely many steps, from
every choice of control and tape.
\item The full configuration graph is a forest. The control $t$
has no outgoing rules. The configurations $(s,0^m)$ and $(t,0^m)$
are in the same component precisely when $\chi=1$, and in that
case their distance is even.
\item The total numbers $m$ of cells, $v$ of controls, and $e$ of
rules can be obtained in logarithmic work space. The count $v$
includes $r$. The count $e$ does not include the two vectors that
will later test connectivity.
\end{enumerate}
The same construction works for a decider with additional polynomially
bounded input indices, encoded in binary. The tape width can be chosen
uniformly for a prescribed polynomial bound on the total input length.
\end{lemma}

\begin{proof}
We give a construction with arbitrary single-cell changes first.
The last step replaces each such change by an even number of local
moves.

\paragraph{Finite control and bit operations.}
Choose an explicit polynomial bound on the number of work squares
of the given decision procedure. The number of tapes and the alphabet
are fixed. Copy the read-only input to bounded tape squares to be
initialized later. Give each symbol a fixed-length binary code.
Include the finitely many head positions, the machine state, and
the stage of the simulation of one step in the control. The number
of possible tuples is polynomial, since the number of heads is
fixed. The source control thereby specifies the positions to read.

At a simulation boundary we store the head positions and machine
state. To simulate one step, read the symbol blocks bit by bit into
the control, preserving each bit. For each read issue two rules,
one for each possible bit. Once all required symbols are known,
use the finite transition table to choose the new symbols, head
positions and state. Write a bit to a specified position by giving
the two alternatives for its old value. A step needing no tape
information can read and preserve any designated cell. The stages
of a single step between boundaries are ordered and have no
backward jumps. Invalid symbol codes when inspected, and head
moves outside the allocated range, can lead to rejection. These
events never occur in the intended run. They need not all be
detected on an arbitrary tape.

\paragraph{Termination on every configuration.}
Let $p$ be the number of bits used so far and let $B$ be a positive
polynomial upper bound on the number of controls at simulation
boundaries. The number of boundary configurations, before adding
a clock, is at most $B2^p$. The genuine computation halts.
A deterministic halting computation cannot repeat a boundary
configuration before it halts, since repetition would force a
cycle in its future.

Add a separate binary counter of width
\[
 p+\lceil\log_2(B+1)\rceil+2.
\]
Initialize it at zero. On every passage from one simulation
boundary to the next require an increment of the counter. One
scan from the low bit to the high bit suffices. A carry in the
control records whether to flip the current bit and whether the
carry propagates. When there is no carry one may continue the
scan preserving the remaining bits. An outstanding carry at the
end means overflow and leads to a rejecting sink. No simulated
operation touches the counter except the scan. There is enough
room to simulate any intended halting run.

Consider a configuration that starts in an arbitrary part of this
description. Inside a simulation step or partway through a carry
scan even a wrong control value can affect at most the first
incomplete step before it reaches a boundary or a terminal region.
The internal stages have a strictly advancing index. Every complete
boundary-to-boundary step thereafter strictly increases the counter
as an integer. Hence even a tape which makes the simulated program
loop forever without the clock cannot give a directed cycle here.

\paragraph{Writing and clearing.}
Attach an acyclic initialization from the fresh control $s$. It
writes $\xi$, the work initialization and the zero counter, using
a chain of fixed positions. An accepting exit from the simulation
must pass through a chain which clears every bit, including input
storage and counter, before going to $t$. Rejecting exits halt
elsewhere. There is no entrance to the initialization chain from the
simulation and no way back from cleanup. The start on blank tape
therefore reaches $(t,0^m)$ exactly on acceptance. Add unused cells
if necessary to ensure $m\ge2$. Extra padding can be initialized
and cleared in the same scans. The construction before subdivision
is deterministic and has no infinite execution on arbitrary data.

\paragraph{Subdivision.}
For a rule preserving bit $b$ at $i$ insert a private control $p_0$
and use two horizontal rules, each reading $b$ at $i$,
\[
 (u,b)\longrightarrow(p_0,b)\longrightarrow(u',b).
\]
This notation suppresses the common contents of all other cells.
For a rule changing $b$ to $\bar b=1-b$, insert two private
controls $h,p_1$ and take the four steps
\begin{equation}\label{gr:four}
 (u,b)\ \longrightarrow\ (h,b)\ \longrightarrow\
 (h,\bar b)\ \longrightarrow\ (p_1,\bar b)\
 \longrightarrow\ (u',\bar b).
\end{equation}
The second arrow is vertical. The other three are horizontal. At
$h$ the bit $b$ forces the flip and $\bar b$ forces the exit. The
rule from $p_1$ is enabled only on $\bar b$. At $p_0$ the wrong
bit disables its only exit. These checks cover all configurations
of the new controls, including ones which are not on the image
of any execution.

Every complete traversal from one old control to the next projects
to the corresponding former step. An execution starting inside
the subdivision reaches an old control or halts after at most
three steps. Thus an infinite execution would project to an
infinite execution before subdivision. Every simulated step now
has even length, including steps in initialization and cleanup.
Finally adjoin the isolated control $r$.

\paragraph{Components.}
By determinism and termination each vertex has a unique eventual
sink, with a sink regarded as its own eventual sink. The two ends
of any edge have the same eventual sink. It follows that every
undirected component contains a unique sink. In a component on
$N$ vertices there are precisely $N-1$ rule applications, one
from each nonsink. A connected multigraph with $N-1$ edges is
a tree, as seen by taking a spanning tree. In particular there
can be no additional parallel edges or loops. The component
containing $(t,0^m)$ has this specific vertex as its sink.
Consequently membership of $(s,0^m)$ in that component is
equivalent to acceptance. On acceptance the directed trajectory
is a simple path and hence realizes the distance, which is even
by subdivision.

\paragraph{Description size.}
The fixed space polynomial and the constant number of positions
in a control permit enumeration by logarithmic-space counters.
A layer of bits of $\xi$ required in initialization can be read
by rescanning the input. Each intermediate control can be named
by its parent rule and its stage. The counts for subdivision
may also be checked directly. If $v_0$ counts the old controls
before adjoining $r$, and $e_0,e_1$ count preserving and changing
rules, then
\[
 v=v_0+e_0+2e_1+1,\qquad e=2e_0+4e_1 .
\]
All indices are polynomially bounded. Hardwiring an additional
index into the initialization requires the same operation as
writing an input bit. One may choose all width bounds for the
largest permitted input length, leaving spare cells unused in
shorter runs. None of these operations asks whether the
computation accepts.
\end{proof}

\subsection{The linear algebra of adding two edges}\label{gr:linear}

We record the dimension test separately from its realization by
polynomials. The test works with unsigned edge vectors and keeps
track of a coefficient which will later permit two inputs of
identical monomial support.

Let $k$ be any field. Give a forest $\mathcal F$ its vertex space
over $k$, with basis $e_u$ indexed by the vertices. To each edge
$\{u,v\}$ associate $e_u+e_v$. Pick two distinct vertices $s_0,t_0$
and an isolated vertex $r_0$ different from both. Suppose that
if $s_0,t_0$ are connected then their distance is even. For
$c\in k^\times$ define
\[
 b_1=e_{s_0}+e_{r_0},\qquad b_2=e_{r_0}+c e_{t_0}.
\]

\begin{lemma}\label{gr:edge}
The forest edge vectors are independent. Modulo their span,
$b_1$ is nonzero and the dimension contributed by $b_1,b_2$
is two, except when $s_0,t_0$ are connected and $c=1$, in
which case it is one.
\end{lemma}

\begin{proof}
In a linear relation the coordinate of a leaf forces its unique
incident coefficient to vanish. Remove that leaf and repeat.
Within a tree, reduction modulo the edge vectors identifies each
vertex with the signed class of a chosen root, the sign being
$(-1)^{\text{distance}}$. This leaves one free coordinate, by
edge independence and the number of edges. Distinct trees give
separate coordinates. In particular $e_{r_0}$ survives, and
$b_1$ is nonzero. When $s_0,t_0$ are disconnected, projection
to their two components gives two independent vectors because
$c\ne0$. Otherwise choose $s_0$ as the root. Even distance
identifies the classes of $s_0$ and $t_0$. In the coordinates
of that component followed by the $r_0$ coordinate the matrix
of the two columns is
\[
 \begin{pmatrix}1&c\\1&1\end{pmatrix}.
\]
Its determinant is $1-c$ and it has a unit entry. This proves the
assertions in every characteristic.
\end{proof}

For instance, for an old path $s_0,u,t_0$ the difference of
the old edge vectors is $e_{s_0}-e_{t_0}$. At $c=1$ it is also
$b_1-b_2$. If instead the old path consisted of just one edge,
the determinant in the calculation would be $1+c$. The even
subdivision avoids this sign change in odd characteristic.
There is no requirement that an arbitrary pair of controls
of the machine have the same parity in its tree.

\section{A short inverse system for all local moves}\label{gr:inverse}

We now make a list of functionals with the following objective.
The length of the quotient defined by their common contractions
will count one copy of the preceding test. Although one local
rule represents exponentially many edges, it will require just
one binomial on the printed list.

\subsection{Coordinates, subsets and contractions}

Use the ordinary polynomial ring
\[
 S=k[x_{i,b},z_u:1\le i\le m,\ b\in\{0,1\},\
                   u\text{ a control}],
\]
with one $z_u$ per control. The coefficient dual of a monomial
$x^\alpha z^\beta$ is written $X^{[\alpha]}Z^{[\beta]}$.
It is the functional taking the coefficient of that monomial.
The dual always denotes functionals supported on finitely many
monomials when we use polynomial expressions in $X,Z$.
For $p\in S$ and a functional $g$ put
\[
 (p\mathbin{\lrcorner}g)(f)=g(pf)\qquad (f\in S).
\]
A contraction by one variable subtracts one from the matching
index, giving zero if the index was zero. In particular
$x_{i,b}\mathbin{\lrcorner}X_{i,b}^{[2]}=X_{i,b}$, including
in characteristic two. All products of functionals used to
define the list involve disjoint sets of variables and mean
tensor products. We write squarefree products without brackets.

Let $\mathcal I=[m]\times\{0,1\}$, and identify a subset
$A\subseteq\mathcal I$ with the squarefree tape monomial
$X_A=\prod_{(i,b)\in A}X_{i,b}$. The pair $\{(i,0),(i,1)\}$ is
cell $i$. Say that $A$ \emph{misses} that cell if it contains
neither member, and \emph{doubles} it if it contains both. A
subset is \emph{full} when it misses no cell. Ordinary bit tapes
are exactly the full subsets with no doubled cells. Thus the
following three counts differ.
\[
 \begin{array}{lc}
 \text{all subsets of }\mathcal I&4^m\\
 \text{full subsets}&3^m\\
 \text{bit tapes}&2^m .
 \end{array}
\]
These counts refer to monomial indices.

For $J\subseteq[m]$ put $\mathcal I_J=J\times\{0,1\}$.
Use the following abbreviations.
\[
\begin{aligned}
 R&=X_{\mathcal I},&
 R_i&=X_{\mathcal I_{[m]\setminus\{i\}}},&
 R_{ij}&=X_{\mathcal I_{[m]\setminus\{i,j\}}},\\
 X_0&=\prod_{i=1}^m X_{i,0},&
 Q_i&=X_{i,0}^{[2]}+X_{i,1}^{[2]} .
\end{aligned}
\]
The subscript $0$ on $X_0$ designates a blank bit tape. The
monomial for the empty subset is the constant functional $1$.
For each $i$ there are three kinds of positive-degree contributions
on the two letters of that cell which will concern us.
\[
 X_{i,0},X_{i,1}\quad\text{in degree one},\qquad
 X_{i,0}X_{i,1},Q_i\quad\text{in degree two}.
\]
In particular the two square terms of $Q_i$ constitute only one
direction. Keeping this extra quadratic direction will allow the
smoothing to take a first difference in the direction
$X_{i,0}+X_{i,1}$ at the same cell.

\subsection{The list and its size}

\begin{definition}[The inverse system list]\label{gr:list}
Fix $c\in k^\times$. The list $\mathcal L_c$ consists of the
following entries.
\begin{enumerate}
\item The pure tape forms
\[
 R,\qquad Q_iR_i\quad(1\le i\le m).
\]
\item For each control $u$, including $r$, the forms
\[
 Z_u R_j\quad(1\le j\le m),\qquad
 Z_u Q_i R_{ij}\quad(i,j\in[m],\ i\ne j).
\]
The ordered indices $i,j$ designate the quadratic cell and a
missing cell, respectively.
\item For a horizontal rule $u\to u'$ reading and preserving bit
$b$ at $i$, include
\[
 (Z_u+Z_{u'})X_{i,b} R_i.
\]
For a vertical rule with control $h$ and cell $i$, include
\[
 Z_h(X_{i,0}+X_{i,1}) R_i.
\]
\item The two closing forms are
\[
 (Z_s+Z_r)X_0,\qquad (Z_r+cZ_t)X_0.
\]
\end{enumerate}
Write $V_c$ for the span of all contractions of all entries,
including the entries themselves. Define $C_c=S/V_c^\perp$,
where $V_c^\perp$ consists of polynomials killed by every
functional in $V_c$. At $c=1$ write $\mathcal L,V,C$.
\end{definition}

The list is not required to be minimal. Its entries are individually
homogeneous and the degrees can differ. The complete inventory is
\[
\begin{array}{l|r|c|c}
 \text{entry type}&\text{number}&\text{degree}&
     \text{terms per entry}\\ \hline
 R&1&2m&1\\
 Q_iR_i&m&2m&2\\
 Z_uR_j&vm&2m-1&1\\
 Z_uQ_iR_{ij}&vm(m-1)&2m-1&2\\
 \text{transition}&e&2m&2\\
 \text{closing}&2&m+1&2
\end{array}
\]
For $m=2$ the last degree equals $2m-1$. The formulas remain
valid there. There are $1+m+vm^2+e+2$ entries in $2m+v$
variables. The largest degree is exactly $2m$ since $R$
occurs. In the entries containing a square, each term has one
exponent two and all its other nonzero exponents are one. In
the other entries every term is squarefree. This equality of
exponent patterns \emph{within} an entry is important when changing
from coefficient functionals to ordinary polynomials in characteristic
zero. No square has been introduced in a state variable.

The list has a direct logarithmic-space description for $c=1$,
or for the sign choice $c=-1$. Given the rule description one
can enumerate all the sets of letters by loops over cell and
control indices. Each term can be printed by scanning the variables
in a fixed order. If the rule description is not stored, an index
of a rule suffices to regenerate that rule by the transducer of
Lemma~\ref{gr:forest}. No loop over the complete tapes is used.
Both closing forms are printed even when one will be redundant.

\begin{lemma}\label{gr:dual}
The space $V_c^\perp$ is a homogeneous ideal of finite colength,
and $C_c$ is a finite graded local $k$-algebra with dual space
$V_c$. The ideal is the common contraction annihilator of the
listed forms.
\end{lemma}
\begin{proof}
If $f$ is killed by $V_c$, then for $g\in V_c$ and $p\in S$ we
have $g(pf)=(p\mathbin{\lrcorner}g)(f)=0$. This gives the ideal
property. Testing all contractions of the generators on $f$ is
equivalent to testing the contraction by $f$ of every generator
on every polynomial. This proves the annihilator assertion.
The span has homogeneous generators as a vector space, because
contraction by a monomial preserves homogeneity with the indicated
degree decrease. Hence its orthogonal ideal is homogeneous. All
monomials of degree greater than $2m$ are in it. Pair $V_c$ with
the truncation of $S$ through degree $2m$. Ordinary
finite-dimensional duality identifies $V_c$ with the full dual
of the quotient. The degree-zero part of that quotient is $k$
since the list generates the constant functional by contraction
of $R$. The ideal generated by the positive-degree classes is
nilpotent, and every element with nonzero constant term is
invertible by a finite geometric series. This proves locality.
\end{proof}

\subsection{A basis adapted to the geometry}\label{gr:basissection}

It will be useful to keep individual representatives for a basis
of $V_c$. The later deformation will attach these representatives
to points and directions. Along with the scalar choice $c$, use
the integer
\[
 \eta_c=\begin{cases}\chi&c=1,\\0&c\ne1.\end{cases}
\]
Only the proof will use $\eta_c$ to decide whether to retain a
vector. Let $A$ be a subset of the letters outside a specified
cell $i$. When we refer to $A$ as full \emph{outside $i$}, it
must meet every cell other than $i$. There is no requirement of
single occupancy in those cells.

\begin{proposition}[Basis of the contraction span]\label{gr:basis}
The following four families together are a basis of $V_c$ over $k$.
\begin{enumerate}
\item All $X_A$ and all $Q_i X_A$ with $A$ outside $i$ in the
second case.
\item For each control $u$, all $Z_u X_A$ with $A$ missing at
least one cell. Also include $Z_u Q_i X_A$ with $A$ outside $i$
and missing at least one cell other than $i$.
\item For each rule at $i$ and each $A$ full outside $i$, use
the respective horizontal or vertical expression
\[
 (Z_u+Z_{u'})X_{i,b}X_A,\qquad
 Z_h(X_{i,0}+X_{i,1})X_A .
\]
\item Always include $(Z_s+Z_r)X_0$. Include $(Z_r+cZ_t)X_0$
if and only if $\eta_c=0$.
\end{enumerate}
\end{proposition}

\begin{proof}
First include both closing forms in the proposed spanning set.
Every proposed vector is a contraction of an entry. Indeed one
deletes any unwanted letters from the squarefree part of the
corresponding maximal product. For a state-decorated subset
missing more than one cell, choose any one of them as the
missing cell $j$ in the printed generator. When $Q_i$ is
retained, this choice is required to differ from $i$. The
choice does not multiply the number of vectors in the proposed
basis. For either type of rule, contraction of $R_i$ to $X_A$
acts identically on the two terms.

\paragraph{Closure under contraction.}
We check closure of the enlarged spanning set one variable at a
time. Contracting a tape variable of a squarefree part deletes the
letter or gives zero. On a quadratic cell, contraction by
$x_{i,b}$ changes $Q_i$ to $X_{i,b}$. When a missing cell
was required outside that quadratic cell it remains missing.
Contracting the state variable on a vector of family two yields
a pure tape vector. All other state contractions on such a
vector are zero.

A state contraction on a rule vector yields a linear combination
of squarefree tape monomials. A contraction at the read cell
removes its only literal from every surviving term, so that
family two applies. A contraction outside the read cell either
leaves a full subset outside that cell, yielding another rule
vector, or makes a cell missing. In the latter case the two
terms separately belong to family two. A contraction on a closing
form either yields a pure tape functional or removes a literal
from $X_0$ and thus produces terms with a missing cell. This
uses the fact that $X_0$ has exactly one literal in every cell.
The proposed set with both closing forms spans all the printed
generators, and its span is stable under every contraction. This
establishes spanning.

\paragraph{Separating monomial supports.}
A vector in family one has no control letter, whereas every term
of every other family has one. Inside family one, the squarefree
terms are independent, and each quadratic pair has supports
disjoint from all others by the squared letter and the outside
subset. Inside family two apply the same argument separately
for each $u$. No support of family two can meet a support of a
rule or closing vector. The former misses some cell, and the
latter meets every cell and is squarefree. This leaves only
families three and four to analyze.

\paragraph{Forests on full subsets.}
On squarefree full supports write $[u,B]$ for the coordinate
vector $Z_uX_B$. The terms of a vector in family three give
two different coordinates. They have precisely the same set
$J$ of doubled positions. On the read cell neither term is
doubled. Outside that cell both terms have the same subset.
Thus each vector lies in one of the direct summands indexed by
$J\subseteq[m]$.

Fix $J$. A full subset with this double set is determined by
one bit on each cell outside $J$. Send it to the bit tape
agreeing there and set all bits on $J$ to zero. Retain the
control as part of the name of the vertex. The assignment of
coordinate vectors to vertices is injective for this fixed $J$.
In the full configuration forest delete every edge from a rule
reading a cell in $J$, then restrict to vertices with bits zero
on $J$. An application of a surviving horizontal rule requires
the prescribed bit at the read cell. It changes exactly the
control. An application of a surviving vertical rule has the same
control at both ends and changes exactly that bit. The order of
its endpoints is determined by the required old bit, even
though the displayed vector is an unsigned sum.

It follows that the family-three vectors in this summand are
exactly the unsigned edge vectors of this restricted forest,
with one vector for each surviving edge. More explicitly, for
a given edge the rule is known and the common bits off the
read cell and off $J$ recover the corresponding outside subset
upon inserting both literals at the cells of $J$. Conversely
every such choice defines a rule application. In particular
the change of a vertical rule to the sum of its two possible
literals does not count both orientations of an edge.
Lemma~\ref{gr:edge}, or its leaf elimination argument, proves
independence in this summand. For $J=[m]$ there are no edges.
The direct sum over $J$ proves independence for family three.

\paragraph{The only closure test.}
Family four lives entirely in the $J=\varnothing$ summand. This
summand uses the original bit tapes and hence the entire forest,
with no edges deleted. Apply Lemma~\ref{gr:edge} to the blank
vertices of $s,t,r$. By Lemma~\ref{gr:forest}, the even-distance
condition is fulfilled and the endpoints are connected exactly
when $\chi=1$. The second closing form can and must be deleted
from the enlarged set precisely at $\eta_c=1$. This proves the
basis assertion.
\end{proof}

Note that different full subsets can support terms of the same
vertical vector. Treating each full subset as its own separate
graph would omit this edge. Only the set of doubled positions
is held fixed in the independence argument. The distinction
will matter again when vertical vectors are obtained by varying
a point in the two coordinates of one cell.

\subsection{Length and the position of the change}

\begin{theorem}[Exact length]\label{gr:length}
For the family of Definition~\ref{gr:list}, define the integer
\begin{equation}\label{gr:K}
 \begin{aligned}
 K={}&4^m+m4^{m-1}\\
 &+v\big(4^m-3^m+m(4^{m-1}-3^{m-1})\big)\\
 &+e3^{m-1}+2 .
 \end{aligned}
\end{equation}
Then
\[
 \dim_k V_c=\dim_k C_c=K-\eta_c .
\]
In particular the unit-coefficient list has length $K-\chi$.
The integer $K$ can be computed in polynomial time without
deciding acceptance. The contribution containing $\eta_c$ is
entirely in degree $m+1$.
\end{theorem}

\begin{proof}
Family one has $4^m$ squarefree choices. Each of $m$ quadratic
cells leaves $4^{m-1}$ choices for the remaining cells. Family
two has $4^m-3^m$ squarefree choices per control since at least
one cell must be missed. For each quadratic cell its complement
must miss another cell, giving $4^{m-1}-3^{m-1}$ choices.
Family three has $3^{m-1}$ choices per rule, with either one of
the two literals or both literals available at each other cell.
Family four has $2-\eta_c$ members, all of degree $m+1$.
By Proposition~\ref{gr:basis} these counts give the dimension,
and Lemma~\ref{gr:dual} identifies it with the algebra length.
The integers $v,e,m$ are computable without running the
simulation. All integers in \eqref{gr:K} have
$O(m+\log(v+e+2))$ bits, so direct binary arithmetic suffices.
\end{proof}

The formula can be refined to an identity of Hilbert series, useful
for checking that the closure has produced just one defect. Put
\[
 A(y)=(1+y)^2,\qquad B(y)=2y+y^2 .
\]
The two polynomials count subsets of the two literals at one
cell by cardinality, respectively allowing and forbidding the
empty subset. The coefficient two here is an integer count,
even over a field of characteristic two.

\begin{corollary}\label{gr:hilbert}
The Hilbert series of $C_c$ in the standard grading is
\[
\begin{aligned}
 \sum_{d\ge0}\dim_k (C_c)_d\, y^d
  ={}& A(y)^m+my^2 A(y)^{m-1}\\
    &+vy\big(A(y)^m-B(y)^m\big)\\
    &+vmy^3\big(A(y)^{m-1}-B(y)^{m-1}\big)\\
    &+e y^2 B(y)^{m-1}+(2-\eta_c)y^{m+1}.
\end{aligned}
\]
In particular every graded dimension outside degree $m+1$ is
polynomial-time computable from the construction. The top degree
is $2m$, with dimension $1+m+e$. The embedding dimension is
$2m+v$.
\end{corollary}

\begin{proof}
Count the homogeneous vectors in the four families. In the first
family an exceptional quadratic cell costs two degrees, and all
other cells can be arbitrary. In the second, the control costs a
degree and we subtract the subsets missing no cell outside the
selected quadratic, if one is used. In the third, the control
and the read literal cost two degrees, and the other $m-1$
cells must be nonempty. The last two possible basis members
have degree $m+1$. Duality preserves dimensions in each degree.
One can multiply the displayed polynomials by repeated
convolution, since the degrees and coefficient bit lengths are
polynomial. The coefficient of $y^{2m}$ comes only from the
first and third families, using $m\ge2$. The linear coefficient
is $2m+v$ and the algebra is generated in degree one, giving
the embedding dimension.
\end{proof}

The change in length is already visible in a single graded
component. The middle degree at the level of the final
homogeneous form will refer to a different degree. In particular,
the coefficient of $y^{m+1}$ is not itself the rank of the final
middle flattening. That flattening will see the whole algebra.

\subsection{One relation under a change of coefficient}

The list with $c=1$ is integral, and the construction above can
be followed before passing to any field. We describe exactly
where a nonunit invariant factor could enter if the last coefficient
is allowed to vary. This also gives a check on the use of signs
in characteristic two.

\begin{proposition}\label{gr:smith}
Let $c$ be a nonzero integer. Form the integer matrix with one
column for each monomial contraction of each generator of
$\mathcal L_c$ through order $2m$. Express the columns in the
basis of coefficient functionals of degrees at most $2m$.
Allow zero rows and columns. All nonzero Smith factors are
one, with at most one exception. On acceptance, if $|c-1|>1$,
there is exactly one nonunit nonzero factor and it is $|c-1|$.
At $c=1$ on acceptance the associated pivot is zero. On rejection
there is no exceptional factor, independently of $c$.
\end{proposition}
\begin{proof}
Use all four families, retaining both closing vectors regardless
of independence. The spanning proof in Proposition~\ref{gr:basis}
uses only integral combinations and monomial contractions, in
both directions. It therefore identifies the column lattice with
the integral span of this enlarged set. Replacing a system of
generators by another for the same image lattice leaves the
cokernel in the fixed codomain unchanged.

In the pure and missing-cell parts a disjoint square pair can be
replaced by a coordinate vector through subtracting one coordinate
from the other. Every such vector has its own pair of coordinates.
The remaining vectors in these parts are coordinate vectors. In
each forest component choose a root and order vertices by increasing
distance from that root. The root vector together with the sum
of each nonroot vertex and its parent is a unimodular basis,
since the change is triangular with diagonal ones. Thus forest
edges give unit pivots and their quotient has the integral root
coordinates of the proof of Lemma~\ref{gr:edge}. Removing the
components with no closing vectors now leaves a rectangular
matrix on at most three coordinates.

On rejection the coordinates of $s$ and $r$ give a two-row
minor of the two new columns with determinant one, since in the
basis with these vertices as roots the corresponding two rows are
$(1,0)$ and $(1,1)$. On acceptance the remaining matrix is
$\left(\begin{smallmatrix}1&c\\1&1\end{smallmatrix}\right)$.
Eliminate its first column and row using their unit pivot.
The other entry becomes $1-c$. All operations are integral and
invertible on the indicated free groups.
\end{proof}

For $c=-1$ the integer two that appears on acceptance distinguishes
odd characteristic from characteristic two. In characteristic two,
changing the sign leaves the input literally unchanged. At $c=1$
the rank defect occurs in every characteristic exactly on acceptance.
The unit-factor calculation refers to the matrix of the entire
contraction list. It makes no assertion that every minor of the
original matrix has magnitude at most one.

\subsection{A two-cell check}

Consider the following small forest, with $m=2$, controls
$s,h,p,t,r$ and the following four rules. Each refers to the first
cell.
\[
\begin{array}{c|cc|cc}
 &\text{old control}&\text{old bit}&\text{new control}&
 \text{new bit}\\ \hline
 1&s&0&h&0\\
 2&h&0&h&1\\
 3&h&1&p&1\\
 4&p&1&t&1
\end{array}
\]
The second cell is arbitrary. This example illustrates
\eqref{gr:four} and the counting argument directly. Its terminal
$t$ is reached from the blank start with first bit one, so the
distinguished blank end is disconnected. It is the blank-end
test that matters. The example already satisfies the conditions
on the forest needed for the rank calculation with $\chi=0$.
We have $v=5$ and $e=4$. The four dimensions before adding them
are
\[
 16+2\cdot4=24,\qquad
 5\big(16-9+2(4-3)\big)=45,\qquad
 4\cdot3=12,\qquad 2 .
\]
Their sum is $83$. For the vertical rule, the three outside
choices give three independent vectors
\[
\begin{aligned}
 &Z_h(X_{1,0}+X_{1,1})X_{2,0},\\
 &Z_h(X_{1,0}+X_{1,1})X_{2,1},\\
 &Z_h(X_{1,0}+X_{1,1})X_{2,0}X_{2,1}.
\end{aligned}
\]
The third one lies in the summand where cell two is doubled.
Omitting all such doubled edges would lose one dimension per
rule in this example. The Hilbert series from
Corollary~\ref{gr:hilbert} is
\[
 1+9y+28y^2+38y^3+7y^4.
\]

For a connected version, use the two horizontal steps
$(s,0)\to(p,0)\to(t,0)$ at the first cell, with the same five
controls and no other rule. Then $e=2$ and the endpoints of the
blank test are joined by a path of length two. Now $K=77$.
At $c=1$ the length is $76$ and at any other nonzero $c$ it is
$77$. Only the coefficient of $y^3$ changes in this latter
comparison. In these computations the additional control $r$
has been included in the missing-cell dimension, even though
it takes no part in a rule. Its blank coordinate is needed for
the closing path.

The list so far specifies the length and a basis of the dual
space. To use it for a border rank upper bound we now need to
establish smoothability. The distinctions between rule types and
the single allowed quadratic cell are what permit a deformation
with exactly this many independent functionals.

\section{Splitting the contraction algebra}\label{sec:sg-splitting}

The count in Theorem~\ref{gr:length} gives a finite scheme. To obtain a border
rank upper bound from that count, we need to separate the scheme into
points. Even for schemes supported at the origin this is an additional
requirement. We prove it by exhibiting the points. We shall also keep
track of the degrees of their coordinates and of the poles of the
linear combinations used to recover the special fibre. This extra
information gives a direct approximation by paired evaluations later.

All constructions in this section are over an arbitrary field $k$.
We write
\[
 \mathcal O=k[\tau]_{(\tau)},\qquad L=k(\tau).
\]
Reduction modulo $\tau$ is denoted by a bar. Thus a limit of a scalar
means evaluation at zero of a rational function regular there. For a
functional on a polynomial ring this condition is imposed separately
on every polynomial. Over the reals or complexes these same formulas
give ordinary limits. Using rational functions also allows the
construction over finite fields, where a limit need not be accessible
by taking a sequence of distinct scalars of the ground field.

\subsection{The claim and its quantitative form}

Write $c$ for the nonzero coefficient on $Z_t$ in the second closing
generator, with $c=1$ the original case. Use the list of
Definition~\ref{gr:list}, and abbreviate $V_c,C_c$ to $V,C$ for this calculation.
Lower-case letters denote coordinates on affine space. Thus the
coefficients extracted by $X_{i,b}$ and $Z_u$ correspond to
$x_{i,b}$ and $z_u$ respectively. We use $P$ for the polynomial
ring in these coordinates in this section.

\begin{theorem}[Splitting the one-bit algebra]\label{thm:sg-one}
Let
\[
 b=\begin{cases}K-\chi&c=1,\\K&c\ne1.\end{cases}
\]
There is a finite free $\mathcal O$-algebra of rank $b$, generated
by images of the coordinates of $P$, with special fibre $C$ and
generic fibre $L^b$. A basis may be chosen with the unit as its
first element. The generic points are distinct, include the origin,
and have polynomial coordinates of degree at most $2m+5$ in $\tau$.
They all specialize to the origin.

More precisely, for these same points $p_1,\ldots,p_b$, every
$\varphi\in V$ is the specialization of a functional
\begin{equation}\label{eq:sg-numerators}
 \sum_{l=1}^b
 \frac{a_l(\tau)}{\tau^d(\tau-1)}\,\operatorname{ev}_{p_l},
 \qquad d=4m+6,\qquad
 a_l\in k[\tau],\quad\deg a_l\le d+1 .
\end{equation}
The expression as a whole is regular on each polynomial. In
particular $C$ is smoothable after extension to an algebraic closure.
For $k=\mathbb R$ the laws of real split algebras approach its law
in the ordinary topology.
\end{theorem}

The number $b$ in this theorem is the unknown whose variation is at
issue. The reduction will print the list irrespective of its value.
There is no step that asks the reduction to print a set of $b$ points
or to decide whether a closing direction has become redundant.

\subsection{Certifying a special fibre by differences}

We first isolate the flatness argument. It avoids taking limits
of unbounded coordinates in a chosen basis of the dual.

\begin{lemma}[Evaluation criterion]\label{lem:sg-criterion}
Let $P=k[y_1,\ldots,y_n]$ and let $V$ be a $b$-dimensional space of
$k$-linear functionals on $P$. Suppose $V^\perp$ is an ideal.
Let $p_1,\ldots,p_b\in\mathcal O^n$ be pairwise distinct over $L$.
Suppose each member of a basis of $V$ is the reduction of an
$L$-linear combination of the $b$ evaluations which takes integral
values, meaning values in $\mathcal O$, on every monomial.
Then the image $\mathcal C$ of the map
\[
 P\otimes_k\mathcal O\longrightarrow \mathcal O^b,\qquad
 f\longmapsto\big(f(p_l)\big)_{1\le l\le b},
\]
is free of rank $b$ over $\mathcal O$, with
\[
 \mathcal C/\tau\mathcal C\simeq P/V^\perp,\qquad
 \mathcal C\otimes_{\mathcal O}L=L^b .
\]
If $b>0$, the basis can be chosen to begin with the unit.
\end{lemma}

\begin{proof}
The image is an $\mathcal O$-submodule of a finite free module,
so is finitely generated and free since $\mathcal O$ is a principal
ideal domain. For any fixed point and each other point choose
one coordinate which separates them. Multiplying the corresponding
linear factors, each normalized over $L$ to take value one at
the fixed point and zero at the other, gives its coordinate
idempotent in the generic fibre. Thus the rank is $b$.

A combination in the hypothesis defines an $\mathcal O$-linear
functional on $\mathcal C$. Indeed the combination depends only on
the evaluation vector, and takes values in $\mathcal O$ on every
such vector by linearity. It therefore gives a functional on the
special fibre. The natural map $P\to\mathcal C/\tau\mathcal C$
is surjective. Pulling back the reduced functionals under it gives
the original basis of $V$. They are consequently independent on
the special fibre, which has dimension $b$. They form its full
dual, so the kernel of the map from $P$ is exactly $V^\perp$.

When $b>0$, the vector of ones in $\mathcal C$ does not lie in
$\tau\mathcal C$, since it does not even lie in $\tau\mathcal O^b$.
Extend its residue to a basis and lift the remaining basis vectors.
The change of basis determinant is nonzero modulo $\tau$, hence a
unit. This gives a basis of the asserted kind.
\end{proof}

Two details of the lemma are useful. First, reduction is taken in
$\mathcal C$ itself. Reducing only the ambient vectors of polynomial
values would see a single point when all the points coalesce. For
example the subalgebra generated by $(0,\tau)$ and the unit in
$\mathcal O^2$ has basis $(1,1),(0,\tau)$. The latter vector has
nonzero residue in this basis and its square is $\tau$ times itself.
The special fibre has a nonzero element of square zero. Second,
the pole orders in the coefficients of an evaluation combination
do not affect descent to the special fibre once its values on all
monomials are integral. In the example the difference of the two
coordinate evaluations divided by $\tau$ detects the second basis
element.

\begin{lemma}[A marked point]\label{lem:sg-character}
In the situation of Lemma~\ref{lem:sg-criterion}, if one of the
points is identically the origin, projection to that coordinate
defines an $\mathcal O$-algebra homomorphism
$\mathcal C\to\mathcal O$ whose reduction is evaluation at the
origin. Its kernel is free with a basis which, together with the
unit, gives a basis of $\mathcal C$.
\end{lemma}
\begin{proof}
The projection is split by the unit map. Its kernel is a direct
summand and is free by the same module argument. The projection
on polynomial values is evaluation at the origin before reduction.
\end{proof}

In a basis starting with the unit, the multiplication table has
entries regular at zero. For all but finitely many parameter values
over the algebraic closure where these entries are defined, the law
is split. To see this, choose representatives of the basis as
polynomials over $\mathcal O$. The matrix of their evaluation vectors
has nonzero determinant over $L$. Avoid the finitely many poles and
zeros needed for this matrix and its inverse. The evaluation matrix
then gives a change of basis to coordinatewise multiplication.
Consequently the special law belongs to the Zariski closure of split
laws in the space of structure constants with fixed unit. Over
$\mathbb R$ we may avoid the same exceptional values on an interval
punctured at zero. Over any field the embedding of the family in
affine space is already specified by the surjection from
$P\otimes_k\mathcal O$.

\subsection{Tape nodes and their directions}

For a set $S$ of tape literals let $p(S)$ have tape coordinate
$\tau$ at the members of $S$ and zero elsewhere. Its control
coordinates are all zero. Call these the ordinary nodes. Write
\[
 a=\tau^2 .
\]
For each position $i$ and subset $S$ of the literals outside that
position, let $p_i(S)$ have both coordinates of position $i$ equal
to $a$, and use the ordinary rule on all other coordinates. Again
the control coordinates vanish. These are the exceptional nodes.
Only one exceptional cell is allowed in a node. In particular
there are
\[
 4^m + m4^{m-1}
\]
nodes before any directions are attached. They are distinct over
$L$, since $0,\tau,a$ are distinct there.

A direction is a vector in the control coordinates alone. Write
$\mathbf e_u$ for the coordinate vector of $z_u$. To each node
attach a list of directions as follows.

\begin{enumerate}
\item At $p(S)$ with $S$ missing some cell use all $v$ control
directions $\mathbf e_u$.
\item At $p(S)$ with $S$ full, for each horizontal rule at $i$
requiring $b'$ with controls $u,u'$ use
$\mathbf e_u+\mathbf e_{u'}$ if $S$ contains exactly the required
literal at $i$. There is no such direction from that rule when
both literals are present. At the node corresponding to $X_0$
also use $\mathbf e_s+\mathbf e_r$ and, if retained in the basis
of Proposition~\ref{gr:basis}, $\mathbf e_r+c\mathbf e_t$.
\item At $p_i(S)$ where $S$ misses another cell take all
$v$ directions.
\item At $p_i(S)$ where $S$ meets every other cell use
$\mathbf e_h$ for every vertical rule at cell $i$ with private
control $h$.
\end{enumerate}

The lists at an individual node consist of independent vectors.
For the full ordinary nodes, the identification of a control vector
with its corresponding linear combination of $Z_u$ multiplied by
the tape monomial of $S$ is injective. The directions are taken
from an independent sublist of the basis already counted in
Proposition~\ref{gr:basis}. The exceptional directions at a fixed full outside
subset are distinct coordinate vectors, since each vertical rule
has its own control. At the remaining nodes independence is
immediate.

Let $e_{\mathrm{hor}}$ and $e_{\mathrm{ver}}$ be the numbers of
horizontal and vertical rules and let $\ell$ be the number of
retained closing vectors. In particular
$\ell=2-\chi$ if $c=1$ and $\ell=2$ if $c\ne1$.
The numbers of directions are given by the following table.
\[
\begin{array}{l|r}
 \text{location}&\text{number of directions}\\ \hline
 \text{ordinary, missing a cell} & v(4^m-3^m)\\
 \text{ordinary, full, horizontal} & e_{\mathrm{hor}}3^{m-1}\\
 \text{ordinary, closing} & \ell\\
 \text{exceptional, missing another cell}
     & vm(4^{m-1}-3^{m-1})\\
 \text{exceptional, vertical} & e_{\mathrm{ver}}3^{m-1}
\end{array}
\]
For each horizontal rule its read cell is fixed to the one required
literal, and all other cells have three possible full subsets.
A vertical rule uses the one exceptional position and the same
three choices elsewhere. Adding the nodes themselves gives
\[
 4^m+m4^{m-1}
 +v\bigl(4^m-3^m+m(4^{m-1}-3^{m-1})\bigr)
 +(e_{\mathrm{hor}}+e_{\mathrm{ver}})3^{m-1}+\ell=b.
\]

The directions specify actual additional points. For each node $p$
retain $p$ itself and, for each direction $\xi$ at it, take one point
\[
 p+\varepsilon\xi,\qquad \varepsilon=\tau^{2m+5}.
\]
Different nodes are separated by their tape coordinates. At a fixed
node the translated points and the node itself are distinct by the
independence just proved. There are exactly $b$ points, including
$p(\varnothing)=0$. They have polynomial coordinates of the claimed
degree. We next show why this distribution of the $b$ points works.

\section{The specialization calculation}\label{sec:sg-calculation}

We work with coefficient functionals, so all the differences below
are identities on monomials. They do not involve ordinary second
derivatives or division by a factorial.

\subsection{Three elementary differences}

On one coordinate write $E_\alpha$ for evaluation at $\alpha$.
The functionals
\[
 E_0,\qquad D_\tau=\frac{E_\tau-E_0}{\tau}
\]
specialize to the constant and first coefficient functionals.
Indeed $D_\tau$ vanishes on $1$ and takes value $\tau^{j-1}$ on
the $j$-th power for $j\ge1$. In a group of coordinates use their
tensor product, putting $D_\tau$ in every chosen coordinate and
$E_0$ elsewhere. For a subset $S$ this gives the functional
\begin{equation}\label{eq:sg-cube}
 D_S=\frac{1}{\tau^{|S|}}\sum_{T\subseteq S}
 (-1)^{|S|-|T|}E_{p(T)}
\end{equation}
on the indicated tape coordinates. We use the same notation on
a group omitting one cell. Its specialization extracts precisely
the squarefree coefficient indexed by $S$, including when other
monomials have exponents greater than one.

Now write $E_{\alpha,\gamma}$ for evaluation on a pair $(x,y)$.
We need two functionals using the point $(a,a)$.
First put
\begin{equation}\label{eq:sg-q}
 U_\tau=
 \frac{E_{a,a}-E_{0,0}-
       (a/\tau)(E_{\tau,0}+E_{0,\tau}-2E_{0,0})}{a^2-a\tau}.
\end{equation}
The denominator is $\tau^3(\tau-1)$.
The numerator vanishes on $1,x,y$. On $x^j$ and $y^j$,
for $j\ge2$, the value of the quotient is
\[
 \frac{a^j-a\tau^{j-1}}{a(a-\tau)}
   =\sum_{h=0}^{j-2}a^{j-2-h}\tau^h .
\]
Thus the value is one at $j=2$ and tends to zero at larger $j$.
For $u,v>0$,
\[
 U_\tau(x^u y^v)=\frac{a^{u+v-1}}{a-\tau}
              =\frac{\tau^{2(u+v)-3}}{\tau-1}.
\]
In particular the mixed quadratic has zero limit. The limiting
functional extracts the sum of the two pure square coefficients,
which is $Q_i$ when this calculation is performed in cell $i$.
The cancellation of the constant and linear terms and the value
on a square require no assumption about the characteristic.

The second functional is
\begin{equation}\label{eq:sg-vertical}
 J_\tau=\frac{E_{a,a}-E_{0,0}}a .
\end{equation}
It is zero on constants and has value $a^{u+v-1}$ on $x^u y^v$
for $u+v\ge1$. Its limit is the sum of the two first coefficient
functionals. The difference from \eqref{eq:sg-q} is important.
To obtain a vertical edge we need only the control direction at
$(0,0)$ and at $(a,a)$. A direction at each of $(\tau,0)$ and
$(0,\tau)$ would increase the size of the point set if it had to
be imposed at full nodes.

For clarity, on the indicated monomials the calculations give
\[
\begin{array}{c|cccccc}
 &1&x&y&x^2&xy&y^2\\ \hline
 U_\tau&0&0&0&1&\tau/(\tau-1)&1\\
 J_\tau&0&1&1&a&a&a
\end{array}
\]
and every higher monomial has zero limiting value for each row.
The first functional uses the ordinary points to remove the
linear effect of the exceptional point. The second uses precisely
that linear effect.

\subsection{Adding a control to a difference}

If $p$ is a node with direction $\xi$, let
\[
 D_{p,\xi}=\frac{\operatorname{ev}_{p+\varepsilon\xi}
                    -\operatorname{ev}_p}{\varepsilon}.
\]
On a monomial $x^\alpha z^\gamma$ in tape and control coordinates,
its value is zero for $|\gamma|=0$. For $|\gamma|\ge1$ the value is
\[
 x^\alpha(p)\,\varepsilon^{|\gamma|-1}\xi^\gamma .
\]
For $|\gamma|=1$ this is the indicated first control coefficient
multiplied by the tape evaluation. For $|\gamma|\ge2$ it is divisible
by $\varepsilon$ in $\mathcal O$. Accordingly, in a combination of
tape evaluations with coefficients of pole order at most $2m+1$,
replacing every evaluation by $D_{p,\xi}$ with the same available
$\xi$ gives the tape limit multiplied by $\sum_u\xi_u Z_u$.
Indeed the terms of control degree at least two then have order at
least $2m+5-(2m+1)=4$. The check applies to every degree of the
input polynomial, independently of the degrees in the list.

For pure tape expressions use full evaluations at the untranslated
nodes with zero control coordinates. Three estimates give the pole order bound just used.
\begin{enumerate}
\item The ordinary difference uses at most $2m$ factors of
$\tau^{-1}$.
\item A difference with $U_\tau$ uses at most $2m-2$ ordinary
factors and the order-three pole from \eqref{eq:sg-q}.
\item A difference with $J_\tau$ uses at most $2m-2$ ordinary
factors and the order-two pole from \eqref{eq:sg-vertical}.
\end{enumerate}
The control difference itself costs $2m+5$ further factors of
$\tau^{-1}$. Hence all coefficients in the final linear combinations
can be written with common denominator $\tau^{4m+6}(\tau-1)$.
Their new numerators have degrees at most $4m+7$. In fact an
ordinary or vertical term before clearing has the form
$\alpha/\tau^j$ with $j\le4m+6$ and $\alpha\in k$. A quadratic
term has the form $(\alpha+\gamma\tau)/(\tau^j(\tau-1))$ with
the same bound on $j$. Arbitrarily many terms can be added without
increasing these degree bounds.

\subsection{Checking the support of every difference}

An expression for a limiting functional would be of no use if it
called for a direction omitted in the node count. We check availability
for each class of the basis separately.

\paragraph{Pure tape.}
Use \eqref{eq:sg-cube} for every squarefree coefficient. For the
product of $Q_i$ and a squarefree coefficient outside cell $i$,
use $U_\tau$ on that cell and the ordinary difference on the
others. Every tape point in this combination has ordinary coordinates
except possibly in cell $i$. The list of nodes contains them all.

\paragraph{A missing cell.}
If a squarefree tape subset omits both literals of cell $j$, every
subset used in \eqref{eq:sg-cube} omits the same cell. All control
directions are available there, so its product with $Z_u$ for any
$u$ is obtained by $D_{p,\mathbf e_u}$. For a term with $Q_i$ the
outside subset misses some $j\ne i$. The products of
\eqref{eq:sg-q} with the outside differences preserve this missing
cell, whether the point at cell $i$ is ordinary or exceptional.
Thus any required control factor is again available.

\paragraph{Horizontal transitions.}
For a horizontal edge at cell $i$ the target tape subset $S$
contains the required literal alone at $i$ and a full subset
elsewhere. Use the ordinary difference on $S$ with direction
$\mathbf e_u+\mathbf e_{u'}$. Each $T\subseteq S$ either misses a
cell or still has exactly the specified read literal at $i$.
In the first case our list contains the two coordinate directions.
If it does not contain the sum itself as a single direction, take
\[
 D_{p,\mathbf e_u}+D_{p,\mathbf e_{u'}}.
\]
Its first control coefficient is the required sum and its
higher-degree error still vanishes by the same bound. In the second
case the list contains the edge direction at the full node. This
check includes choices which pass from a doubled cell outside $i$
to a singly occupied cell.

\paragraph{Vertical transitions.}
Let $S$ be the chosen full subset away from the read cell $i$.
For a vertical edge with private control $h$ use $J_\tau$ in
cell $i$ and the ordinary difference on $S$ elsewhere. Use the
direction $\mathbf e_h$ throughout. At $(0,0)$ the read cell is
missing, and at $(a,a)$ either some other cell is missing or the
vertical direction is in the exceptional list. We obtain the
functional
\[
 Z_h(X_{i,0}+X_{i,1})\prod_{(j,b')\in S}X_{j,b'} .
\]
All vertical edges on the full outside subsets were retained.
Losing one of those independent edges would have changed the
budget of exceptional directions.

\paragraph{Closing directions.}
The monomial $X_0$ uses exactly one literal in each cell. Every
proper subset misses a cell. Use each retained closing direction
at its full node and the corresponding linear combination of
coordinate differences at smaller nodes. For the second closing
direction the coefficients are $1,c$ on the controls $r,t$.
They reproduce the required weighted vector in every characteristic.
If that vector was omitted from the basis it is already a linear
combination of the other vectors by Proposition~\ref{gr:basis}. Its omission
does not change the functional space to be recovered.

\begin{proof}[Proof of Theorem~\ref{thm:sg-one}]
The preceding constructions give integral lifts for a basis of
$V$. They use exactly the same $b$ points. Lemma~\ref{lem:sg-criterion}
therefore identifies the special fibre with $C$. The stated pole
and degree bounds give \eqref{eq:sg-numerators} for a basis and
hence for every linear combination over $k$. The origin is a fixed
point of the family. Lemma~\ref{lem:sg-character} supplies the
marked projection. The final assertions follow by specialization
of the multiplication table.
\end{proof}

\begin{remark}
The proper subsets of an ordinary node supporting an edge need
not support the edge as a single vector of our list. It is sufficient
that the needed vector belong to the span of the available control
directions there. The proof takes linear combinations of first
differences at the translated points. Taking instead an evaluation
at the sum of the directions would require a new point and would
invalidate the count.
\end{remark}

\section{One algebra for a whole output}\label{sec:sg-pack}

The one-bit construction gives one dimension drop. A numerical
rank statement for a longer output requires operations which amplify
these drops with the correct integer weights. We also need control
of how the coefficient functionals are lifted at the points. We
give both calculations over the same parameter $\tau$.

\subsection{The output statement}

\begin{theorem}[Packing the output]\label{thm:sg-pack}
Let $w$ be a nonnegative integer computed in deterministic polynomial
space on the reduction input, with $w<2^q$ for a known
polynomially bounded bit length $q\ge1$ supplied or computable
in polynomial time. One can print in polynomial time an integer
$B$ and a list of homogeneous divided-power forms $g_1,\ldots,g_s$
of positive, polynomially bounded degrees on polynomially many
coordinates. Each generator is a monomial or a binomial. Its
coefficients are one. All terms in a given generator are squarefree,
or each term has precisely one exponent two and all other exponents
at most one. Their contraction span has dimension
\[
 b=B+w
\]
over every field, and the corresponding quotient $C$ is graded
local. It admits a split family as in Theorem~\ref{thm:sg-one}.
One may append polynomially many monomials, each a squarefree
product of a positive polynomial number $j$ of fresh letters,
disjoint from all other alphabets. Each such addition increases
$B$ by $2^j-1$.

For bit $i$ numbered from zero let $m_i$ be the tape width used
for that bit. Set
\begin{equation}\label{eq:sg-d}
 d=\max\left(\{1\}\ \cup\
     \{4m_i+6+i:0\le i<q\}\ \cup\
     \{j:\text{degree }j\text{ appended}\}
    \right).
\end{equation}
Every member of the contraction span has a lift
\eqref{eq:sg-numerators} with this $d$ and the same set of $b$
polynomial points. Their coordinate degrees are at most $d$.
\end{theorem}

Only the output length, not the values of the bits, enters the
preparation of the list. The algebra $C$ attached to this new list
continues to be given by a quotient of a polynomial ring on the
listed coordinates. Its exponentially large multiplication table
is never required as input.

\subsection{Scaling a contribution by a power of two}

Let $\mathcal G$ be any nonempty list used so far and let $V$
be its contraction span. Take $i$ fresh divided-power letters
$Y_1,\ldots,Y_i$ and replace each member $g$ of the list by
\[
 g\,Y_1\cdots Y_i .
\]
For $i=0$ use the empty product. The new contraction span is
$V\otimes_k W_i$, where $W_i$ has the $2^i$ squarefree monomials
on these letters as a basis. To prove equality, contractions in
the old and new coordinates commute and act on separate tensor
factors. Every subset of the fresh letters is obtained by contracting
exactly its complementary subset. Applying the old contractions
before or after this operation gives the asserted spanning set.
The dimension is multiplied by $2^i$, and the quotient is
\[
 C\otimes_k k[y_1,\ldots,y_i]/(y_1^2,\ldots,y_i^2).
\]
Indeed the displayed quotient has the required dual, since the
monomials with exponents zero or one form the standard basis of
the second factor.

The points for the new list are pairs consisting of an old point
and a vertex of $\{0,\tau\}^i$. They are distinct over $L$,
and the origin remains a point. Tensor each old lift with a
difference on the new coordinates as in \eqref{eq:sg-cube}.
On a mixed monomial the two values multiply. Hence the lift
specializes to the corresponding tensor of coefficient functionals.
If the old denominator is $\tau^{d_0}(\tau-1)$, the new denominator
can be taken to be $\tau^{d_0+i}(\tau-1)$. A difference in $j$
of the new coordinates adds $j$ to the power of $\tau$ in the
denominator. Padding by $\tau^{i-j}$ in its numerator preserves
the degree bound $d_0+i+1$. This proves the stated control under
scaling, and proves smoothability by Lemma~\ref{lem:sg-criterion}.

The same ordinary cube on $j$ letters gives a split family for the
list consisting solely of the squarefree product of those letters.
For a common denominator $\tau^j(\tau-1)$, multiplying each cube
difference numerator by the appropriate power of $\tau$ and by
$\tau-1$ gives degree at most $j+1$.

\subsection{Combining lists without duplicating the constant}

Consider two lists on disjoint alphabets, each giving a finite
graded local quotient with residue field $k$. Assume their
contraction spans contain the constant coefficient functional.
This holds in the applications since some monomial of a generator
can be contracted to its nonzero coefficient. Regard both dual
spaces as spaces of functionals on the combined alphabet by
evaluating the other coordinates at zero. Their intersection
then consists exactly of the line of the constant coefficient
functional. All contractions in the other alphabet kill a
generator, so the contraction span of the union is their sum.
In particular its dimension is the sum of the two dimensions
minus one.

In algebra language the new quotient is the fibre product over $k$
of the two local quotients. If they are written
$C_1=k\oplus\mathfrak m_1$ and $C_2=k\oplus\mathfrak m_2$,
using their constant maps, the resulting vector space and product are
\[
 \begin{gathered}
 C_1\times_k C_2=k\oplus\mathfrak m_1\oplus\mathfrak m_2,\\
 \mathfrak m_1\mathfrak m_2=0 ,
 \end{gathered}
\]
with each internal product retained. The map from the joint
polynomial ring is given by restriction to the two coordinate
subspaces and taking the given quotients. It is onto because
polynomials with the same constant term can be combined by adding
them and subtracting that term. Its kernel annihilates exactly the
sum of the two dual spaces in the sense that the kernel is their
common orthogonal.

For our point families the fibre product has a particularly direct
smoothing. Place each point set on its own coordinate subspace
with all other coordinates zero and identify the origin. Those
subspaces intersect only at zero. Thus the generic point count
is precisely the new dimension. Each lift supported on an old
point set still applies to the combined set by using zero weights
elsewhere. On a monomial using any new letter outside the selected
alphabet it vanishes, which is the required extension. The same
argument applies to the other list, so their lifts together
specialize to a spanning set of the correct dimension.
This proves the claim by Lemma~\ref{lem:sg-criterion}. It also
describes the family algebraically. By Lemma~\ref{lem:sg-character},
the two free families have a distinguished projection to $\mathcal O$.
Their fibre product is a free module consisting of a shared unit
and the two projection kernels. Polynomials realize all its elements
by the same subtraction of the common constant term as over $k$.

For several lists the dimension correction is one per extra list.
Take the maximum $d$ of the individual exponents $d_i$ in their
denominators. Multiply each corresponding numerator by
$\tau^{d-d_i}$. Degrees are still at most $d+1$, even after adding
weights at the common origin. There is no multiplication of the
factors $\tau-1$ across lists because the operation is a sum of
functionals.

\begin{proof}[Proof of Theorem~\ref{thm:sg-pack}]
Write $w=\sum_{i=0}^{q-1}2^i w_i$. For bit $i$ use a polynomial-space
decider for $\chi_i=1-w_i$, with the ordinary closing choice $c=1$.
Such a decider may compute the full output and read its indicated
bit. The polynomial-space bound can be taken uniformly in the
index. Let $K_i$ be the explicit constant in Theorem~\ref{gr:length} for
this machine. The dimension is $K_i-1+w_i$. Scale it by $2^i$
using the fresh squarefree product, with separate alphabets across
bits. Taking the union gives
\begin{align*}
 b&=\sum_{i=0}^{q-1}2^i(K_i-1+w_i)-(q-1)\\
  &=\left(\sum_{i=0}^{q-1}2^i(K_i-1)-(q-1)\right)+w.
\end{align*}
Use the parenthesized integer for $B$. The same combination rule
gives the claimed increment for an extra disjoint monomial.
All quotients are graded with a one-dimensional degree-zero part
and nilpotent positive part, so they are local.

The multiplication by a fresh squarefree product preserves the
exponent pattern within each generator. The number of copies of
a list is one per bit, even when the dimension multiplier is large.
The degree increase of each generator is at most $q-1$ in this
step. Degree, support count, alphabet size and the bit lengths of the
$K_i$ and $B$ are polynomially bounded. The formulas for the
constants require only integer arithmetic on numbers of that size.
The one-bit bound $4m_i+6$, the increase by $i$ in scaling, and
the maximum in the combination step give precisely
\eqref{eq:sg-d}. The preceding constructions give all assertions
about the points and their lifts.
\end{proof}

For example, for three output bits the respective contributions to
the dimension are
\[
 K_0-1+w_0,\qquad 2(K_1-1+w_1),\qquad
 4(K_2-1+w_2).
\]
Two dimensions are lost in the union, one for each further copy
of the constant. The resulting offset is
$K_0+2K_1+4K_2-9$. This subtraction occurs before any passage to
a single inverse system or to a homogeneous rank problem. Those
later operations have their own changes in dimension.

\subsection{A common denominator for a labelled list}

The quantitative bounds allow one to work on the polynomial ring
directly, with no choice of a basis of the algebra during its
deformation. This is useful when an upper bound must keep track of
the number of different evaluations of a parameter.

Take either one of the one-bit lists, including the weighted closing
choice, or a list of Theorem~\ref{thm:sg-pack}. Let $y$ denote all
its polynomial coordinates and $g_1,\ldots,g_s$ the generators in
the corresponding dual coordinates. Use new polynomial coordinates
$w_1,\ldots,w_s$ with dual letters $W_1,\ldots,W_s$. In this
subsection the lower-case $w_j$ are independent variables. The
integer output is no longer used. Define the functional
\[
 F=\sum_{j=1}^s W_j g_j
\]
on $k[y,w]$. Thus $F$ vanishes in label degree zero and in label
degrees at least two, and $F(f(y)w_j)=g_j(f)$.

\begin{proposition}[Paired evaluations]\label{prop:sg-difference}
Use $b=\dim_k C$, and $d=4m+6$ for the one-bit list or
\eqref{eq:sg-d} for the combined list. Put
\[
 J=2d+1,\qquad \beta=\tau^J(\tau-1).
\]
There exist $b$ pairs of points $p_l^+,p_l^-$ on the extended
alphabet, with polynomial coordinates over $k$ of degree at most
$J+1$ in $\tau$, such that for every $f\in k[y,w]$
\begin{equation}\label{eq:sg-paired}
 \sum_{l=1}^b\big(f(p_l^+)-f(p_l^-)\big)
       \equiv -\tau^J F(f)\pmod{\tau^{J+1}} .
\end{equation}
In particular the sum divided by $\beta$ is regular at zero and
specializes to $F(f)$. The same pairs and scalar weights work
simultaneously for all degrees.
\end{proposition}

\begin{proof}
Choose lifts of the generators using the same $b$ points $p_l$.
Write the weights of the lift of $g_j$ as
\[
 \lambda_{lj}=\frac{a_{lj}(\tau)}{\tau^d(\tau-1)},\qquad
 \deg a_{lj}\le d+1 .
\]
Thus $\sum_l\lambda_{lj}f_0(p_l)$ is regular and specializes to
$g_j(f_0)$ for every polynomial $f_0$ on the old alphabet.
For each $l$ put
\[
 p_l^-=(p_l,0),\qquad
 p_l^+=\left(p_l,\big(\beta\lambda_{lj}\big)_{j=1}^s\right).
\]
All new coordinates have the form $\tau^{d+1}a_{lj}(\tau)$.
They vanish to order at least $d+1$ and have degree at most
$2d+2=J+1$. The old coordinates already have degree at most $d$.

Verify the congruence on a monomial in the labels with a polynomial
coefficient $f_0(y)$. In label degree zero the two evaluations
cancel within each pair. In degree one with label $w_j$ their sum
of differences is
\[
 \beta \sum_l\lambda_{lj}f_0(p_l).
\]
Since the sum on the right is integral with residue $g_j(f_0)$,
and $\beta\equiv-\tau^J$ modulo $\tau^{J+1}$, this is the desired
congruence. In label degree at least two every positive evaluation
is divisible by $\tau^{2d+2}$ and each negative evaluation
vanishes. This proves \eqref{eq:sg-paired} and the statement
about the limit.
\end{proof}

The exponent choice accounts for possible poles in each separate
weight. In particular, integrality of each linear combination
$\sum_l\lambda_{lj}f_0(p_l)$ by itself would give no control on
a sum involving products of the weights for different labels.
The bound on their individual poles makes every term in label
degree two vanish after normalization, even before summation.
Including the factor $\tau-1$ in $\beta$ makes the translated
coordinates polynomials rather than rational functions.

For a polynomial of total degree at most $R$, the left side of
\eqref{eq:sg-paired} has degree at most $R(J+1)$ in $\tau$.
More generally any finite list of such tests gives a vector-valued
polynomial of the same degree bound, all of whose coefficients
below $J$ are zero. Over a field with at least $R(J+1)+1$ elements
a single choice of that many distinct parameter values suffices
to recover its coefficient of degree $J$ by linear interpolation
when $J\le R(J+1)$. The lower-degree vanishing can be used before
taking products. The first possible coefficient in a product of
$k'$ such vectors under a multilinear operation has degree $k'J$,
and there it is the same operation on their degree-$J$ coefficients.
This observation concerns the existence of short expressions. The
reduction does not need to compute the weights or to know which
closing direction was retained.

\section{From a short list to one form}\label{sec:assemble}

We give the algebraic part of the reduction separately. It applies
to any list satisfying the hypotheses below. The grid construction
is needed for the simultaneous control of smoothability, support
size and length. In particular we make no general assumption about
smoothability of the algebras defined by sparse inverse systems.

\subsection{The two dualities}

Let $k$ be a field and $S=k[x_1,\dots,x_n]$. A finite functional
on $S$ will mean a linear functional with finite support in the
dual monomial basis. For a multi-index $\alpha$ the symbol
$X^{[\alpha]}$ denotes the functional taking the coefficient of
$x^\alpha$. Thus for $p\in S$ and a functional $g$ the formula
\[
 (p\mathbin{\lrcorner}g)(u)=g(pu)
\]
defines an action. It lowers exponents without multiplying by them.
We use exactly this convention also at a repeated letter.
For the present section let $g_1,\ldots,g_l$ be a nonempty list
of nonzero finite functionals. Set
\begin{align*}
 V&=\sum_{\nu=1}^l S\mathbin{\lrcorner}g_\nu,\\
 I&=\{p\in S:g_\nu(pu)=0\text{ for every }\nu,u\in S\},\\
 C&=S/I,\qquad b=\dim_k C.
\end{align*}
Then $I$ is an ideal and $V=C^*$ canonically under evaluation.
Indeed $I$ is the common kernel of $V$. All monomials above
the largest degree in the list are in $I$, so the assertion
reduces to double annihilation in a finite vector space. This is
the module form of inverse-system duality \cite{Macaulay,IK}.
The quotient is local with residue $k$, since its coordinate
generators are nilpotent.

We next use a second duality. Form an algebra on the direct sum
of $C$ and its full vector-space dual by
\begin{equation}\label{eq:ideal-law}
 (a,u)(b',v)=(ab',av+b'u),\qquad (av)(x)=v(ax).
\end{equation}
The second summand is a square-zero ideal. The unit is $(1,0)$.
This is the idealization, or trivial extension, by the dual module.
The Gorenstein property of such extensions is classical
\cite{Fossum}. We will need the actual functional and its
coordinates, so we prove the required assertions directly.

\begin{proposition}\label{rk:ideal}
In $l$ new letters $W_\nu$, put
\[
 F=\sum_{\nu=1}^l W_\nu g_\nu,\qquad
 D=1+\max_\nu\deg g_\nu .
\]
Here each $W_\nu$ has divided exponent one and is multiplied
externally with a functional in the $X$ variables. The algebra
\[
 A=k[x_1,\ldots,x_n,w_1,\ldots,w_l]/\operatorname{Ann}(F)
\]
is the algebra in \eqref{eq:ideal-law}. In particular its length is
$h=2b$. The functional $\lambda(a)=F(a)$ on $A$ has perfect
multiplication pairing $(a,a')\mapsto\lambda(aa')$. Every product
of more than $D$ coordinate classes is zero.
\end{proposition}
\begin{proof}
Use the homomorphism to the idealization that sends $x_i$ to
$(\overline x_i,0)$ and $w_\nu$ to $(0,g_\nu)$. The image contains
$C$ and the $C$-span of the $g_\nu$, hence the whole algebra.
Evaluation $(a,u)\mapsto u(1)$ pulls back to $F$. Indeed a monomial
with no label has zero value. A monomial with one label $w_\nu$
returns $g_\nu$ on the remaining monomial, and two labels give
zero. The pairing on the idealization is
\[
 ((a,u),(b',v))\longmapsto v(a)+u(b').
\]
It is nonsingular by testing against each summand in turn. This
argument works also in characteristic two. By surjectivity, belonging
to the kernel of the homomorphism is equivalent to pairing to zero
after multiplication by every polynomial. This is precisely
membership in $\operatorname{Ann}(F)$. The last assertion follows
from the degree bound on $F$.
\end{proof}

The degree here is a filtration bound. The list is allowed to contain
generators of different degrees. For example the closing vectors
and the pure tape terms in the grid generally have different
degrees. Treating $F$ as a homogeneous form at this point would
discard exactly the information we want to keep.

\begin{lemma}\label{rk:smooth}
Suppose $C$ is the special fibre of a finite free commutative
unital algebra over a discrete valuation ring with residue field
$k$, and the generic fibre splits as a product of $b$ copies of
the fraction field. Then $A$ admits a family with split generic
fibre of length $2b$, after a choice of a sufficiently high power
of the uniformizer. Over an algebraically closed field the same
smoothability implication holds for closures of algebra laws.
\end{lemma}

\begin{proof}
Let $\mathcal C$ denote the free algebra over the ring $\mathcal O$
and $L$ the fraction field. On the free module
$\mathcal C\oplus\operatorname{Hom}_{\mathcal O}(\mathcal C,\mathcal O)$
form the law \eqref{eq:ideal-law}. Over $L$ the primitive idempotents
of $L^b$ and their dual basis put this law in the form of a product
of dual-number algebras. More explicitly, with $e_i$ the idempotents
and $\epsilon_i$ the dual basis,
\[
 e_i e_j=\delta_{ij}e_i,\qquad
 e_i\epsilon_j=\delta_{ij}\epsilon_j,\qquad
 \epsilon_i\epsilon_j=0.
\]
Change only the last products to
$\epsilon_i\epsilon_j=\delta_{ij}a\epsilon_i$. This is associative
and unital, and split for every $a\ne0$ because $u(u-a)$ has
two different roots. In the original free basis the correction
has structure constants $a$ times a fixed finite list of elements
of $L$. Choose $a$ to be a power of the uniformizer with valuation
large enough that every correction belongs to the maximal ideal
of $\mathcal O$. The law then has coefficients in $\mathcal O$,
and associativity and the unit identity descend by injectivity
into $L$. Reduction gives exactly $A$.

Alternatively \eqref{eq:ideal-law} depends polynomially on the
structure constants of the first algebra in a fixed basis. For a
split algebra the preceding dual-number deformation places its image
in the closed locus of smoothable laws of length $2b$. The inverse
image of this locus is closed and contains all split laws of length
$b$, so contains their closure as well.
\end{proof}

\subsection{The common value of two border ranks}

Let $y_1,\ldots,y_N$ be the coordinate classes in $A$, including
the labels, and $y_0=1$. Write $E=k^{N+1}$ with basis
$e_0,\ldots,e_N$. The following tensor is given by its entries on
basis words, equivalently as a multilinear form on $E$:
\begin{equation}\label{eq:moment}
 T_d(e_{i_1},\ldots,e_{i_d})=\lambda(y_{i_1}\cdots y_{i_d}).
\end{equation}
We use $d\ge 2D$, allowing both even and odd $d$. The basic
reduction uses the even degree $2D$. The entries are constant on
words of a given multiplicity. For a multi-index $\alpha$ on the
positive letters the entry with $d-|\alpha|$ zeros is exactly the
coefficient of the dual monomial of index $\alpha$ in $F$. This
follows from Proposition~\ref{rk:ideal} even when that coefficient
is zero. In particular writing down the nonzero multiplicity
coordinates costs one additional index per term. It requires
neither a basis of $C$ nor a multiplication table of $A$.

\begin{theorem}[The pairing construction]\label{rk:pair}
Let $D\le a\le d-D$. The flattening of $T_d$ across $a$ slots
and $d-a$ slots has rank $h=2b$. If $C$ has a split smoothing as
in Lemma~\ref{rk:smooth}, then over an algebraic closure
\[
 \operatorname{rank}\operatorname{Flat}_{a,d-a}(T_d)
 =\underline R(T_d)=\underline R_{\rm sym}(T_d)=2b .
\]
Here symmetric rank uses scalar weights in tensor coordinates.
Over the reals a smoothing split over $\mathbb R(\tau)$ and regular
at zero gives the same upper bound in the Euclidean closure with
real scalar weights.
\end{theorem}

\begin{proof}
The word map
\[
 q_j:E^{\otimes j}\longrightarrow A,\qquad
 e_{i_1}\otimes\cdots\otimes e_{i_j}\longmapsto
 y_{i_1}\cdots y_{i_j}
\]
is onto for $j\ge D$. Indeed every element is a linear combination
of monomials of degree at most $D$ and the remaining positions
can be filled with $e_0$. The flattening factors through $q_a$,
the perfect pairing $A\to A^*$, and the injection $q_{d-a}^*$.
It has rank exactly $h$. A simple tensor has flattening rank
at most one and the rank bound by a given integer is closed by
minors. This proves the lower bound even after forgetting symmetry.

For the reverse inequality use the free family for $A$ from
Lemma~\ref{rk:smooth}. Lift the coordinate elements arbitrarily,
using the actual unit for $y_0$, and lift $\lambda$ to the dual of
the free module. Form \eqref{eq:moment} over the base. In the
generic split algebra each coordinate projection $\rho_i$ is a
character. If $a_i$ is the value of the lifted functional on its
primitive idempotent, the generic tensor is
\[
 \sum_{i=1}^{h} a_i
 \left(\sum_{j=0}^N \rho_i(y_j)e_j^*\right)^{\otimes d}.
\]
Every polynomial vanishing on sums of $h$ such powers vanishes on
the generic tensor, hence on the special one. This remains true
when the decomposition coefficients have poles, because the tensor
entries themselves are regular. After base change one can make this
argument directly with the equations of the secant cone. Over
$\mathbb R(\tau)$ specialize at real parameters tending to zero,
avoiding the finitely many nonzero poles of the decomposition.
For the algebra-law formulation the same argument uses regularity
of the unit near any unital law. The linear equations saying that
multiplication by the unit is the identity have a unique solution,
so an invertible minor solves them regularly on the unital locus.
\end{proof}

The upper and lower bounds use different hypotheses. The lower
bound uses generation in bounded degree and nondegeneracy. The upper
bound uses the smoothing. We will see below how part of the argument
survives in the absence of that hypothesis.

\subsection{Ordinary coefficients, a pure power and irreducibility}

We now work in characteristic zero. The diagonal polynomial of a
symmetric tensor is obtained by evaluating all slots on the same
vector. The change from a multiplicity coordinate to a polynomial
coefficient is a multinomial factor. Even a list of zeros and ones
can fail to have unit polynomial coefficients after this operation.

\begin{theorem}[Sparse conversion]\label{rk:binary}
Assume that the generators $g_\nu$ are individually homogeneous,
that all terms within each $g_\nu$ have the same exponent multiset,
and that the nonzero coefficients are one. Then a diagonal change
of variables in the diagonal polynomial of $T_d$, followed by
addition of one pure power on a new variable, gives an absolutely
irreducible homogeneous polynomial $P_d$ with unit nonzero
coefficients. For the smoothable lists above its complex ranks satisfy
\begin{equation}\label{eq:finalrank}
 \underline R_{\rm sym}(P_d)=\underline R(T(P_d))
 =\operatorname{rank}\operatorname{Flat}_{a,d-a}(T(P_d))=2b+1
\end{equation}
for every $D\le a\le d-D$. Here $T(P_d)$ denotes the symmetric
tensor with diagonal $P_d$. If one generator has a nonzero scalar
$c$ in place of one of its ones, the same change gives that scalar
in the corresponding monomial and all the conclusions about ranks
use the length for that value of $c$.
\end{theorem}

\begin{proof}
Use $Z$ for the homogenizing coordinate, $W_\nu$ for labels, and
$X$ for the original variables. A term $W_\nu X^{[\alpha]}$ of
$F$ contributes
\[
 \frac{d!}{(d-1-|\alpha|)!\prod_i\alpha_i!}
 \,Z^{d-1-|\alpha|}W_\nu X^\alpha
\]
times its original coefficient. The fraction is a positive integer
depending only on $\nu$ and $d$. Replace $W_\nu$ by $W_\nu$
divided by that integer. This is a single invertible linear
transformation, the same in every slot. Hence it preserves both
ranks and all flattening ranks. In the reduction we simply print
the resulting unit coefficients. Distinct labels separate generators
even when the same term occurs in different generators.
The only remaining added term is $U^d$ with a fresh variable $U$.

The matrix of the new flattening has the old matrix and one new
one by one identity block, with the other mixed words giving zero.
This supplies the lower bound $2b+1$. One additional power supplies
the matching upper bound. We have used no additivity theorem for
border rank.

For irreducibility view the resulting polynomial as $LW_1+Q$ over
the polynomial ring in all other variables over an algebraic
closure. The coefficient $L$ is nonzero and independent of $U$.
The polynomial $Q$ is monic of degree $d$ in $U$. A common
irreducible divisor must be independent of $U$ and divide its
leading coefficient one. Thus the expression is primitive and
linear in $W_1$, which proves absolute irreducibility by Gauss's
lemma. The argument uses only the final list. It works over any
field where the indicated coefficients remain nonzero, independently
of the characteristic-zero tensor conversion.
\end{proof}

\begin{remark}
In even degree the real assertion uses signed powers. An unsigned
sum of real even powers is nonnegative, and the same holds in its
Euclidean closure. A polynomial of the displayed shape can take
negative values by varying $W_1$ at fixed other coordinates where
$L\ne0$. Over $\mathbb C$ each nonzero scalar is absorbed into a
linear form, so this issue does not affect complex Waring rank.
\end{remark}

\section{Recovering the unique minimum scheme}\label{sec:uniqueness}

Is it possible that a completely different collection of points
explains the small border rank in Theorem~\ref{rk:binary}?
We answer the corresponding question about finite schemes. We
work over an algebraically closed field. All assertions about the
polynomial with ordinary coefficients use characteristic zero.
In the tensor convention the argument is characteristic free.

For a projective embedding by a space of sections $L$, the affine
cone over the span of a finite scheme $Y$ is the annihilator of
the kernel of restriction of $L$ to $Y$. Equivalently it is the
image of the transpose of restriction. This convention includes
tangent directions and higher infinitesimal information. The least
length of a spanning scheme is the cactus rank. Taking the closure
of the union of such spans for length at most $r$ gives the
corresponding border test, called border cactus rank here.
We use the Veronese embedding in the symmetric problem and the
Segre embedding in the ordinary problem. See
\cite{BB,BJ,BK,BR} for these methods and related distinctions
between ranks defined by schemes and by limits.

\begin{lemma}[Equality in the length bound]\label{un:sat}
Suppose sections in two spaces $L_1,L_2$ multiply into the
embedding space. Pair them by applying a tensor in the span of
$Y$ to their product. The pairing has rank at most
$\operatorname{length}Y$. At equality both restriction maps
onto the sections of the respective line bundles on $Y$ are
surjective. Their kernels are exactly the left and right
kernels of the pairing.
\end{lemma}

\begin{proof}
On each local component a line bundle is free of rank one. Thus
each restriction target has dimension the length of $Y$. A section
restricting to zero gives zero when multiplied by any section on
the opposite side and then evaluated by the tensor. Comparing
codimensions proves all the assertions.
\end{proof}

\subsection{The base scheme at the first surjective degree}

Use the coordinates of Theorem~\ref{rk:pair} before any diagonal
change. Let $z$ be the unit coordinate and $y$ stand for all
remaining coordinates, including labels. Assume $D\ge2$ and that
$F$ has exactly one label in every term. In the affine chart
$z=1$ embed $\operatorname{Spec} A$ by the chosen generators of
$A$. Write $L_j$ for the kernel of the map
\[
 k[z,y]_j\longrightarrow A,\qquad p\longmapsto p(1,\bar y).
\]
This map is surjective for $j\ge D$.

\begin{lemma}\label{un:base}
For every $j\ge D$, the common zero scheme of $L_j$ is precisely
the indicated copy of $\operatorname{Spec} A$.
With one further coordinate $u$ the kernel of
\begin{equation}\label{un-q}
 k[z,y,u]_j\longrightarrow A\times k,\qquad
 p\longmapsto\big(p(1,\bar y,0),p(0,0,1)\big)
\end{equation}
cuts out the disjoint union $Z$ of this scheme in $u=0$ and the
reduced $u$-point. This second map is also onto.
\end{lemma}

\begin{proof}
Each $y_i^D$ annihilates $F$. Indeed no degree $D$ term can be
a pure power, and all lower terms are killed. Hence there is no
support at infinity, using $y_i^j$ if necessary. In the affine
chart we must check that elements of degree at most $D$ generate
the annihilator ideal. Each monomial of degree $D+1$ has a
degree $D$ divisor whose label count differs from one. If both
kinds of letters occur, deleting a label and deleting an ordinary
letter give different counts. Otherwise the count in every divisor
is zero or $D$. Such a divisor annihilates $F$, since at degree
$D$ only an exact match contributes. Thus all terms above degree
$D$ can be discarded individually in an ideal relation. The
remaining relation homogenizes to degree $j$ with $z$. This proves
the first assertion including its scheme structure.

For the second assertion the forms in $L_j$ still vanish, and
$u^j$ supplies the extra image coordinate. The kernel contains
$uz$ and each $uy_i$ multiplied by every monomial of degree $j-2$.
On any standard chart we can cancel a power of the invertible
coordinate. Thus on the $u$-chart we obtain the reduced point,
and on each other chart we obtain $u=0$ and the preceding ideal.
Conversely every equation in the kernel vanishes on this union.
\end{proof}

The degree in this argument is controlled by the highest monomial
of a functional. A general regularity estimate in terms of the
length could be exponential in the input size. Even the improvement
from $D+1$ to $D$ matters at degree $2D$, where we have no spare
slot in the middle flattening.

\subsection{Allowing every slot to move independently}

Let $T$ be the tensor of \eqref{eq:moment} with the extra $u$-power
and write $R=2b+1$. Its points are in the projective space of
linear forms, so the $z,y,u$ of Lemma~\ref{un:base} are coordinate
functions on that space. Write $T^{\boxtimes s}$ for the tensor
obtained from $s$ copies by grouping corresponding slots. It is
still symmetric of order $d$, with one-slot space the tensor product
of $s$ copies of the original one. Let $Z_s$ denote the image of
$Z^s$ by the Segre embedding into this larger projective space.

\begin{theorem}\label{un:unique}
For every $s\ge1$, both cactus ranks and both border cactus ranks of
$T^{\boxtimes s}$ equal $R^s$. In the Veronese problem the only
spanning scheme of length $R^s$ is $Z_s$. In the Segre problem
with $d$ independent slots it is the diagonal copy of $Z_s$.
Both actual ranks are strictly larger than $R^s$. All conclusions
hold after the simultaneous coordinate change of
Theorem~\ref{rk:binary}. They also hold without the extra point,
with $R=2b$ and the corresponding change of $Z$.
\end{theorem}

\begin{proof}
The functional $\lambda\oplus 1$ on $A\times k$ expresses $T$
through restriction to $Z$ in degree $d$. Tensoring these
functionals gives the analogous assertion for $Z_s$. Explicitly,
a product of $d$ linear coordinates on the enlarged space,
each coordinate indexed by a tuple of length $s$, restricts to
the product in the $s$ factors of the corresponding words.
This verifies the assertion on a spanning set of sections.
Passing to the diagonal in $d$ projective spaces gives the
ordinary assertion. Lengths multiply since the coordinate rings
tensor over the field.

The flattening in $D$ slots against the remaining slots has
rank $R^s$ by the Kronecker product formula. This holds for
any choice of the $D$ slots. Replacing ordered words by monomials
does not change the rank, since it just removes duplicate rows
and columns. Lemma~\ref{un:sat} applies in both settings and the
minors giving this lower bound apply also to closures.

We prove uniqueness first for a scheme $Y$ in the full product.
Choose two slots and include them in a set of $D$ slots. Every
equation
\[
 a_i b_j-a_j b_i
\]
in their respective coordinates, times an arbitrary coordinate
in each of the other $D-2$ chosen slots, belongs to the left
kernel by symmetry. At equality Lemma~\ref{un:sat} makes all
these products vanish on $Y$. On each standard chart choose
the extra coordinates invertible and cancel. Thus the two slots
are equal as morphisms on $Y$. Indeed locally the relations
identify the ratios to any common nonzero coordinate, and such
charts cover the locus by the same equations on points.
This holds for every pair. Consequently $Y$ is a scheme on the
diagonal. Every degree $d$ monomial lifts to a product in $d$
slots, so the scheme on the diagonal spans in the Veronese sense
as well.

It remains to compute the base scheme of the degree $D$ equations
vanishing on $Z_s$. These equations are precisely the kernel
of the symmetric flattening, again by Lemma~\ref{un:sat}. For
$s=1$ we have Lemma~\ref{un:base}. For general $s$ first impose
the Segre equations inside a single enlarged slot. Swapping one
index between two coordinates gives a quadratic binomial, and
multiplying by arbitrary monomials of degree $D-2$ puts it in
the kernel. Cancellation on charts recovers the quadrics.
For clarity, on the chart of a nonzero entry normalized to one,
swapping an index with that entry expresses each coordinate as
the product of a coordinate with one index changed from the base
and a coordinate with one fewer changes. Iteration recovers the
Segre parameterization with free one-index coordinates, including
the scheme structure.

On this internal product, restriction in degree $D$ surjects onto
multidegree $(D,\ldots,D)$ by arranging the factors of each
monomial in $s$ rows and $D$ columns. A degree $D$ equation of
$Z$ in one row times arbitrary degree $D$ monomials in the other
rows therefore lifts to an equation in our kernel. Canceling local
units in those other rows imposes $Z$ in the selected row.
This cuts out precisely $Z^s$ since all kernel equations vanish
there. Thus any minimum scheme is contained in $Z_s$ and equal
length gives equality.

Finally $A$ has a nonzero square-zero ideal $C^*$ and the product
scheme remains nonreduced. A decomposition with $R^s$ summands
would supply a reduced spanning scheme of length at most $R^s$.
This contradicts the lower bound or uniqueness. Removing the
extra point uses the first map in Lemma~\ref{un:base} throughout.
\end{proof}

This argument does not need smoothability. For the specific
lists in the reduction, smoothability additionally identifies the
two border ranks with the two cactus ranks. In particular replacing
either border rank in the hard instances by either cactus invariant
preserves the decision gap.

\section{Finite powers and the cost of exact decomposition}

The preceding strict inequality concerns actual decompositions.
We give quantitative bounds in both directions. In the first
bound the degree of the smoothing matters. In the second the
number of independent groups of slots matters.

\begin{proposition}\label{un:quant}
Take the complex tensors of Theorem~\ref{rk:binary} obtained from
the one-bit or packed construction. Use $J$ from
Proposition~\ref{prop:sg-difference}, whose local degree parameter
there refers to poles. Here $d$ is the degree of the final form.
For every $s\ge1$ the actual Waring rank of the grouped power is
at most
\[
 \big(1+s(d(J+1)-J)\big)R^s .
\]
If $p\ge 2$ and $d\ge pD$, its actual ordinary rank is at least
\[
 R^s+(p-2)(R^s-2^s).
\]
\end{proposition}

\begin{proof}
Append a unit coordinate to each polynomial point in the paired
formula and a zero in the extra $u$-coordinate. Denote the resulting
vectors by $v_l^\pm$. Before the diagonal change put
\[
 B(\tau)=\tau^J e_u^{\otimes d}+
 \sum_{l=1}^b\left((v_l^-)^{\otimes d}-(v_l^+)^{\otimes d}\right),
\]
where $e_u$ here is the linear form supported on the extra letter.
Testing a word amounts to testing its monomial after deleting the
unit letters, or to testing the extra summand when $u$ occurs.
Thus $B(\tau)=\tau^J T\bmod \tau^{J+1}$. Its degree is at most
$d(J+1)$. Apply the same coordinate change to the entire family.
Now $(\tau^{-J} B(\tau))^{\boxtimes s}$ is polynomial of degree at
most $s(d(J+1)-J)$. At every nonzero argument the expansion has
at most $R^s$ powers. Interpolating the value at zero proves the
first bound. This is the interpolation principle of approximate
algorithms \cite{Bini} with an explicit degree for these forms.

For the other bound undo the diagonal change and group the $d$
slots into $p$ nonempty blocks of size at least $D$. Each block
maps linearly onto
\[
 H=(A\times k)^{\otimes s}
\]
by the word maps, with the extra coordinate evaluated separately
as in \eqref{un-q}. Restrict along linear right inverses. We
obtain the form
\[
 (a_1,\ldots,a_p)\longmapsto \Lambda(a_1\cdots a_p),
 \qquad \Lambda=(\lambda\oplus1)^{\otimes s}.
\]
Grouping and restriction take each ordinary summand to at most
one summand. The displayed form has a perfect two-factor pairing
by tensoring. The algebra has dimension $h_s=R^s$ and $t=2^s$
local components. Indeed each factor is a product of two local
algebras with residue field $k$. In a tensor product of selected
components the sum of the extended maximal ideals is nilpotent
and the quotient is $k$.

We include the short commutative case of the multilinear
Alder--Strassen bound \cite{BMS}. For $p=2$ use the perfect
pairing. For larger $p$, in a decomposition the first factor
functionals span $H^*$, as is seen by setting all but the first
two arguments to one. Choose a basis among them and its dual
basis in $H$. For each residue map choose one dual vector with
nonzero residue there. A linear combination of the at most $t$
chosen vectors can be made a unit, since a finite union of proper
linear hyperplanes cannot fill a vector space over an infinite
field. Substitution of this unit in the first slot kills at least
$h_s-t$ basis summands. Multiplication by the unit in the next
slot is an invertible change, leaving the problem with $p-1$
arguments. Induction gives the asserted bound.
\end{proof}

For example, increasing the degree from $2D$ to $4D$ without
changing the length gives an ordinary rank lower bound of
$3R^s-2^{s+1}$. The border rank remains exactly $R^s$. More
generally, for fixed input and increasing $s$ both actual ranks
have $s$-th roots tending to $R$, while the ratio of actual to
border rank has lower limit at least $p-1$. Thus information
about exact decompositions survives even when the exponential
rates coincide. No ability to print the interpolating decompositions
in polynomial time is asserted.

\section{The computational model and the equality promise}
\label{sec:costs}

The algebra in the construction has a short description. Its dimension
can be exponential in the length of that description. At no stage of
the reduction should one print its multiplication table, a basis of
the contraction span, a decomposition into powers, or a matrix with
one row per machine configuration. We give the precise complexity
statements, including which algorithms need a promise.

\subsection{Inputs for the decision and function problems}

We work first over $\mathbb C$. Take a nonzero homogeneous polynomial
$P$ of positive even degree $d=2D$ in $n$ variables. Here $D$ locally denotes half the input degree, which agrees with the parameter in Proposition~\ref{rk:ideal} at the smallest degree used in the construction. An ordinary
coefficient is specified for each listed monomial. The exponent
vectors are distinct and unlisted coefficients are zero. For the
upper bounds the coefficients can be rationals in binary. For the
principal hardness construction every listed coefficient is one. By
the \emph{sparse model} in the complexity statements we mean that
degree is paid for in unary, or that the degree is subject to a fixed
polynomial bound in the description size. A support given by listing
the $d$ variable occurrences in each term is one such model. All
these conventions are interchangeable on the constructions in the
paper. The number of active variables is at most the number of
occurrences. If an ambient number of variables is given in binary,
we first reindex the active variables. For the tensor ranks this is
legitimate by the inclusion of the active space and the projection
back onto it, both of which take simple tensors to simple tensors
or zero and symmetric powers to powers or zero. The flattening ranks
are unchanged by zero padding. One can also require the full alphabet
to be explicit throughout.

Write $T=T(P)$ for the symmetric order-$d$ tensor whose diagonal
polynomial is $P$. Thus if $a_\alpha$ is the coefficient of $x^\alpha$,
every word of content $\alpha$ in the tensor has entry
\begin{equation}\label{eq:cost-entry}
 T_{i_1,\ldots,i_d}=
 a_\alpha\,\frac{\prod_{j=1}^n\alpha_j!}{d!}.
\end{equation}
For $a_\alpha=1$ and a mixed monomial this need not be one. We will
distinguish this model from a list of nonzero symmetric \emph{word
entries}, where the specified numbers are the right hand sides of
\eqref{eq:cost-entry} themselves.

Define
\[
 m(P)=\operatorname{rank}\operatorname{Flat}_{D\,|\,D}(T).
\]
One can use either all words or one representative for each content
on each side. Indeed all rows with the same content agree and so do
all columns with the same content. With compressed indices $\beta$
and $\gamma$, the entry of this latter matrix is
$a_{\beta+\gamma}(\beta+\gamma)!/d!$, using multi-index factorials.
For comparison, the coefficient of $x^\gamma$ in
$\partial^\beta P$ equals
$a_{\beta+\gamma}(\beta+\gamma)!/\gamma!$. Thus the ordinary matrix
of middle derivatives differs from the compressed matrix by
invertible column scalings. In small characteristic one should work
directly with the contraction matrix in word-entry coordinates.

For an integer $r\ge 0$ written in binary, the main question is
\[
                   \underline R_{\rm sym}(T)\le r\;?
\]
We will separately consider the version with the ordinary tensor
border rank $\underline R(T)$, allowing unrelated vectors in the
different slots. The two \emph{equality promises} will mean
$\underline R_{\rm sym}(T)=m(P)$ and $\underline R(T)=m(P)$,
respectively. The former implies the latter since
\[
             m(P)\le\underline R(T)\le\underline R_{\rm sym}(T).
\]
A further restriction on either promise is that the rank is one of
$r,r+2$. The threshold is included in the input. Throughout, a
many-one reduction to a promise problem maps \emph{every} source
input into the promise, and a membership algorithm is required to
give the correct answer only there.

For function problems, let $\mathcal F$ denote the class of
deterministic polynomial-space functions with output length bounded
by a polynomial. A polynomial-time metric reduction to a function $g$
uses one evaluation, in the form $f(x)=b(x,g(a(x)))$ for
polynomial-time $a,b$. The same output can be represented either by a
bit string or by the binary integer with a leading marker bit. Every
integer output bound below can be enlarged to a known polynomial
bound on its bit length. The output tape of a space-bounded
transducer is write-only.

\subsection{Implicit rank with no determinant stored in memory}

The following calculation is related to the upper bound in
\cite[Section~2]{Huang} for derivative dimensions. A determinant of
the relevant size can itself have exponentially many bits. This is
a separate obstacle from that of accessing the entries.

\begin{lemma}\label{cost:flat}
Suppose integer matrices $A=A(x)$ have dimensions $u$ by $v$ at most
$2^{p(N)}$, where $N$ is the input length and $p$ a fixed polynomial.
Assume that the dimensions and the signed entries at binary indices
are accessible in polynomial space and that the entries have at most
$p(N)$ bits. Then the rank can be computed in deterministic polynomial
space over $\mathbb Q$ and over a prime field of polynomial-bit
characteristic. The same statements hold for field extensions.
\end{lemma}

\begin{proof}
Empty matrices have rank zero, so suppose both dimensions positive.
Put $M=\max(u,v,2)$.

\paragraph{A coefficient that detects rank.}
First take the entries modulo a specified prime. Write
$D_l(t)=\operatorname{diag}(t,t^2,\ldots,t^l)$. Over this prime field
consider
\[
 F(y,t)=\det(I_u+yD_u(t) A D_v(t)A^{\mathsf T}).
\]
The principal-minor expansion and Cauchy--Binet give
\[
 [y^k]F=
 \sum_{\substack{I\subseteq [u],\,J\subseteq [v]\\
                   |I|=|J|=k}}
 t^{\sum_{i\in I}i+\sum_{j\in J}j}
 \det(A_{I,J})^2 .
\]
The two degrees are at most $M$ and $2M^2$, respectively. At the
actual rank $s$ the contributing pairs are exactly a row basis and
a column basis, chosen independently. To see sufficiency, factor
$A=BC$ with inner dimension $s$ and both matrices of rank $s$.
The two basis conditions imply $B_{I,*}$ and $C_{*,J}$ invertible,
so their product is invertible. Necessity follows by restriction.

Each of the two bases has a unique minimum-weight choice for weights
given by the indices. Indeed, selecting the first possible independent
vector successively gives a basis meeting every prefix in as many
vectors as its rank allows. Its sorted indices are componentwise
minimal, with some strict inequality against any different basis.
The lowest power of $t$ in $[y^s]F$ thus has a single nonzero
contribution. It survives even if the characteristic is two.
All coefficients at larger $y$-degrees vanish. The greatest
$y$-degree with a nonzero coefficient in $t$ is therefore $s$.
Using the unweighted product $AA^{\mathsf T}$ alone could lose rank
over a finite field.

\paragraph{Access to coefficients.}
For completeness we describe the division-free determinant recursion
of Berkowitz \cite{Berkowitz} in the form needed here. For a trailing
square block of size $h$ write
\[
 B=\begin{pmatrix} a&R\\ C&E\end{pmatrix}.
\]
The characteristic polynomial of $B$ is the product of the
characteristic polynomial of $E$ and the formal expansion
\[
 z-a-\sum_{i\ge0}(RE^iC)z^{-1-i}.
\]
This follows from eliminating the lower-left block in $zI-B$ over
formal Laurent series at infinity. The matrix $zI-E$ has inverse
$\sum_{i\ge0}E^iz^{-1-i}$ there. Only the nonnegative powers of
$z$ in the product are needed. Thus the vector of descending
coefficients of the smaller polynomial maps to that of the larger
by a lower triangular rectangular Toeplitz matrix of size
$(h+1)\times h$ with first column
\[
        (1,-a,-RC,-REC,\ldots,-RE^{h-2}C)^{\mathsf T},
\]
where all entries past $-a$ are omitted for $h=1$.
This construction uses only addition, subtraction and multiplication.
It applies in particular to the polynomial ring in $y,t$.

Construct these Toeplitz matrices independently for all trailing
blocks of the matrix defining $F$. Each required power is obtained
by repeated squaring and multiplication of the selected powers.
A matrix product uses balanced binary sums for dot products. The
resulting arithmetic depth is $O(\log^2 M)$ with polynomial size
in $M$. Multiply the rectangular Toeplitz matrices in the correct
order by a balanced product tree and apply the product to the vector
$(1)$ of the empty block. Again the depth is $O(\log^2 M)$.
The last coefficient gives the determinant up to the known sign.

This description permits local generation of the arithmetic
operations. Indices for a trailing block, a binary powering stage,
a row and column, an interval of the product tree, and an interval
of a dot product have $O(\log M)$ bits each. At a product of two
polynomials, to request the coefficient of $y^i t^j$ sum over
\[
              0\le i'\le i,\qquad 0\le j'\le j
\]
the products of the two input coefficients at $(i',j')$ and
$(i-i',j-j')$. All coefficients are taken modulo the prime.
Linear gates use the same index at their inputs. The starting
matrix entries are sums of products of input integers with explicit
monomials and the identity entries. Thus depth-first recomputation
needs only a polynomial number of frames with polynomially many bits
per frame, plus the space for one entry computation. There is no
need to store the full arithmetic circuit. Scanning the final
coefficient rectangle determines the modular rank.

\paragraph{Lifting to characteristic zero.}
The modular rank never exceeds the rational rank. Pick a nonzero
maximal minor over $\mathbb Q$ if the rank is positive. Its absolute
value is bounded by $M!\,2^{Mp(N)}$. In particular it has fewer than
\[
           b=2+M(\lceil\log_2 M\rceil+p(N))
\]
distinct prime factors. Enough primes can be found using integers
of polynomial bit length. For example each prime $\ell\le 2a$
occurs in $\binom{2a}{a}$ to exponent at most
$\lfloor\log_\ell(2a)\rfloor$, by the floor formula for factorials.
Hence
\[
 (2a)^{\pi(2a)}\ge\binom{2a}{a}\ge4^a/(2a+1).
\]
Taking $a=(b+2)^4$ gives more than $b$ primes, by taking logarithms
and using $\log_2(b+2)\le b+1$. Enumerate by trial division through
this bound, retaining the largest modular rank. Some prime avoids
the minor, and the zero-rank case also works. The enumeration uses
polynomial space. Finally field extension does not change which
minors vanish.
\end{proof}

\begin{proposition}\label{cost:middle}
In the sparse model, $m(P)$ is computable in polynomial space.
The same holds for a sparse list of symmetric word entries with
integer coefficients of polynomial bit length in any fixed
characteristic.
\end{proposition}
\begin{proof}
Use word indices for the $n^D$ rows and columns. They have polynomial
bit length, and a single scan of the input determines the coefficient
at the combined content. For ordinary rational coefficients,
multiply the matrix by $d!$ times the product of the listed
denominators, all taken positive. This clears the denominators in
\eqref{eq:cost-entry}. The bit lengths of this product and every
resulting entry are polynomial since $\log_2 d!\le d\log_2 d$ and the
sum of the denominator bit lengths is bounded by the input length.
Apply Lemma~\ref{cost:flat}. In the word-entry version the factorial
conversion is omitted.
\end{proof}

\begin{remark}
The rank computation is deterministic even in a very small finite
field. As a check on why the variable $t$ was introduced, the row
$(1,1)$ in characteristic two gives $AA^{\mathsf T}=0$, whereas
the weighted expression has determinant $1+y(t^2+t^3)$.
The test concerns the formal polynomial, whose value at each
ground-field $t$ can be constant in $y$.
\end{remark}

\section{Decision, exact recovery and a single coefficient}

\subsection{Two possible ranks on every output}

\begin{theorem}\label{cost:main}
The decision problem for complex border Waring rank in the sparse
model is $\mathsf{PSPACE}$-hard under deterministic polynomial-time
many-one reductions. This holds on absolutely irreducible inputs
with all listed coefficients one, even degree and the simultaneous
guarantees
\[
 \underline R_{\rm sym}(T)=\underline R(T)=m(P)\in\{r,r+2\}.
\]
The analogous statement holds with ordinary border rank as the
decision measure. Each problem is $\mathsf{PSPACE}$-complete on
its equality promise, also with the extra two-value guarantee.
\end{theorem}

\begin{proof}
Fix a deterministic polynomial-space decider of a language $L$.
On input $x$ let $\chi$ be its acceptance bit. Generate the list of
the forest construction, using the degree and control bounds fixed
by this decider. Take closing coefficient $c=1$.
By the length calculation and Theorem~\ref{thm:sg-one}, the resulting
local algebra has length $b=K-\chi$ and is smoothable. With $m$ tape
cells, $v$ controls including the extra control and $e$ rules before
closing, the public integer is
\[
 K=4^m+m4^{m-1}
  +v\big(4^m-3^m+m(4^{m-1}-3^{m-1})\big)+e3^{m-1}+2 .
\]
All three parameters are polynomially bounded and computable
from the rule description. In particular the binary expansion of $K$
can be produced in polynomial time by ordinary integer arithmetic.
The prescribed endpoint relation used in the proof of smoothability
is never tested by the reduction.

Apply the idealization, homogenization and irreducibility
construction of Theorem~\ref{rk:binary}. Its length-to-rank formula
gives
\[
       \underline R_{\rm sym}(T)=\underline R(T)=m(P)
       =2K+1-2\chi .
\]
Set $r=2K-1$. Thus membership gives the smaller value, and
nonmembership gives the larger. This is a single output instance.
By Proposition~\ref{cost:middle} the test on either equality promise
is performed by comparison of the implicit rank with $r$.
\end{proof}

\paragraph{Accounting for the polynomial printed.}
The tape alphabet contributes $2m$ literal variables. There is one
state variable per control and one further label for each list
generator in the idealization. In the single-bit construction the
number of generators is
\[
           1+m+v\big(m+m(m-1)\big)+e+2 .
\]
The maximum generator degree is $2m$. In fact the pure generators
have that degree, the missing-cell generators have degree $2m-1$,
the rule generators degree $2m$, and the closing generators degree
$m+1$. In the square terms $Q_i R_i$ and their missing-cell
counterparts only one literal has exponent two in each summand,
and the two terms have the same multiset of exponents. All other
terms are squarefree before the homogeneous padding. Thus the
diagonal rescalings use a common factor on the two terms attached
to each label. With one homogenizing coordinate and one last pure
power, the degree of the final polynomial is $2(2m+1)$ and the
number of terms is at most twice the displayed list size plus one.
In particular the ordinary polynomial has an explicit unit-coefficient
description despite the factorials in \eqref{eq:cost-entry}.

This count also clarifies the role of a sparse encoding. The
reduction uses a list of polynomial length. The size of the middle
flattening is large enough to have rank at least $2\cdot4^m-1$.
A procedure that prints the full list of nonzero tensor words, or
even just one row index for each pivot, would therefore miss the
polynomial-time bound.

\subsection{Choosing the additive constant exactly}

The packed length $B+w$ of Theorem~\ref{thm:sg-pack} permits
subtraction of the known part. We show that one can instead set
that part in advance, provided it is large enough. This improves the
precision of the bit and threshold statements.

\begin{lemma}[Positive length increments]\label{cost:incr}
Given the packed list and a polynomial-bit integer $B'\ge B$, a
polynomial-time construction replaces the length $B+w$ by $B'+w$
with the same smoothability and coefficient properties. The extra
terms are squarefree monomial generators. When $B'>B$, at most
$2\lfloor\log_2(B'-B+1)\rfloor$ extra terms suffice. All their
degrees are at most $\lfloor\log_2(B'-B+1)\rfloor$.
\end{lemma}
\begin{proof}
Append a monomial of degree $j\ge1$ in $j$ fresh variables on its
own alphabet. Its contraction span has dimension $2^j$, with the
constant the only overlap with the old span. This increases length
by $c_j=2^j-1$. The quotient algebra for the monomial is the tensor
product of $j$ dual-number algebras. Its union with the original
list uses the same fibre-product smoothing as in
Theorem~\ref{thm:sg-pack}. We can do this repeatedly on disjoint
alphabets.

To represent $B'-B>0$, start at the largest $c_j$ no greater than
this difference and divide greedily downwards. At each step the
remaining value is strictly smaller than the next larger
denomination $c_{j+1}=2c_j+1$. Thus there are at most two copies
of $c_j$. Since $c_1=1$, the algorithm ends at zero. The resulting
total number of new letters is at most quadratic in the bit length.
All choices depend only on the known difference. When the
difference vanishes no addition is made.
\end{proof}

\begin{example}
To increase length by $25$, take fresh monomials of degrees four,
three and two. Their separate dimensions are $16,8,4$. The three
overlaps with the old constant remove three dimensions. The final
border rank increases by $50$, even though the maximum generator
degree may have changed. The equality argument uses the largest
degree of the \emph{new} list when choosing the homogeneous padding.
\end{example}

\begin{theorem}[Exact recovery from one rank]\label{cost:word}
Let $0\le w(x)<2^q$ be computable in polynomial space with a known
polynomial bit bound $q\ge1$. There is a polynomial-time reduction
to a sparse, absolutely irreducible form with all listed coefficients
one and a known polynomially bounded integer $t>q$ such that
\begin{equation}\label{eq:cost-word}
           \underline R_{\rm sym}(T)=\underline R(T)=m(P)
                  =2^t+1+2w(x).
\end{equation}
The same $t$ can be used for a whole input length, with an
appropriate polynomial upper bound chosen for the machine.
Thus exact evaluation on the respective equality promises is
$\mathcal F$-complete under polynomial-time metric reductions.
The bit of weight two is $\mathsf{PSPACE}$-complete on these
promises.
\end{theorem}
\begin{proof}
Use Theorem~\ref{thm:sg-pack}. Its $q$ single-bit lists each use
polynomially many variables and monomials. The new squarefree
factors have degree at most $q-1$ and disjoint alphabets. They
leave the common exponent pattern within each generator unchanged.
The bit bound on $B$ follows by summing the $q$ shifted lengths,
or directly by bounding each length by $3^l$ for a generator
alphabet of $l$ letters, since every exponent in the list is at
most two. Choose $t>q$ with $2^{t-1}\ge B$ using a polynomial upper
bound on the bit length of $B$. The bound may be taken to depend
only on input length. Take $B'=2^{t-1}$ in Lemma~\ref{cost:incr}.
All degree bounds remain polynomial. Applying Theorem~\ref{rk:binary}
now gives \eqref{eq:cost-word}.

Since $1+2w<2^{q+1}\le2^t$, bits of weights $2$ through $2^q$,
in increasing order, are the corresponding bits of $w$. In particular
one may pack the membership bits for a polynomial list of instances
of a common polynomial-space language into one rank. A variable
output length is handled by the leading marker convention. Taking
$q=1$ gives hardness of the bit of weight two. On each equality
promise Proposition~\ref{cost:middle} gives both membership
assertions, since the rank has at most $1+D\lceil\log_2 n\rceil$
binary digits.
\end{proof}

\begin{corollary}[Crossing a power of two]\label{cost:dyadic}
The threshold in Theorem~\ref{cost:main} may instead be $2^t$,
with promised ranks $2^t-1$ and $2^t+1$. Deciding whether the
number of binary digits of the rank is even is
$\mathsf{PSPACE}$-complete on the equality promise, even on this
family with $t$ even. The exponent $t$ can be fixed per source
input length.
\end{corollary}
\begin{proof}
For a language with acceptance bit $\chi$, pack $w=1-\chi$.
Choose an even $t\ge2$ sufficiently large and use
$B'=2^{t-1}-1\ge B$. The rank is $2^t-1+2(1-\chi)$.
Its number of digits is $t$ on acceptance and $t+1$ otherwise.
The polynomial-space rank algorithm gives the upper bound.
\end{proof}

The thresholds in this corollary change the leading binary position
but the relative separation is still small. The ratio of the two
ranks is $1+2/(2^t-1)$. Consequently counting binary digits exactly
and approximating rank to constant relative precision require
different arguments.

\subsection{An identical support and one negative coefficient}

\begin{theorem}\label{cost:sign}
Equality of complex border Waring ranks of two sparse forms is
$\mathsf{PSPACE}$-hard even under the following simultaneous
conditions. Both forms are absolutely irreducible and have the
same monomial support. The first has all listed coefficients one,
and the second differs only by negating one of them. On each input
both border ranks equal the middle flattening rank. The second
rank minus the first is either zero or two. On this promise the
equality problem is $\mathsf{PSPACE}$-complete, also for ordinary
tensor border rank. The two ranks may be chosen so that the second
is always $2^t+1$ and the first is $2^t+1$ or $2^t-1$.
\end{theorem}
\begin{proof}
Run the single-bit construction with coefficients $c=1$ and $c=-1$
on the terminal term in the second closing generator. Theorems
\ref{gr:length} and \ref{thm:sg-one} give smoothable algebras of
lengths $K-\chi$ and $K$, respectively. The difference is caused
by dependence of two columns on a common component. If the two
old endpoints agree modulo the edge sums, the vectors of the
two closing directions in the quotient are $(1,1)$ and $(c,1)$
after a common choice of coordinates. They agree at $c=1$ and are
independent at $c=-1$ over $\mathbb C$. If the endpoints are
separate, the vectors stay independent for both choices.

For the normalization in the last sentence append the very same
extra monomials to each list, with total increment $2^{t-1}-K$
for sufficiently large $t$, using the proof of
Lemma~\ref{cost:incr}. Assign the same labels on both lists. In
converting symmetric word entries to polynomial coefficients,
the two monomials carrying the second closing label have equal
factorial products. Their relative sign is preserved by the
common rescaling. All other coefficients, including that of the
last pure power, agree. In particular exactly one ordinary
coefficient is changed. The irreducibility argument with the
last pure power needs just a nonzero label coefficient and applies
to either sign.

The resulting rank difference is $2\chi$. Taking the decider for
the complement of the desired language gives equality precisely
on membership. The two flattening ranks can be computed
successively in polynomial space.
\end{proof}

One can equivalently use a variable nonzero coefficient $c$ instead
of the negative sign. On the punctured coefficient line the rank
is constant away from $c=1$. A drop by two at $1$ occurs exactly
when the machine accepts. The parameter family of ordinary forms
has the same diagonal rescalings throughout, independent of $c$.
This explains why merely knowing the support cannot detect the
drop in this comparison problem.

\section{Local degree and tensor powers}

\subsection{Four binary factors per site}

The high exponent on a homogenizing coordinate plays no part in the
local degree of the inverse system prior to homogenization. This
gives a different bounded-degree statement in which the number of
groups of variables grows. We work in tensor coordinates, over an
algebraically closed field.

With $n$ sites use the vector space
\[
 V=\bigotimes_{i=1}^n (k^2)^{\otimes4}.
\]
A partially symmetric simple tensor has the form
$\bigotimes_{i=1}^n v_i^{\otimes4}$, with a scalar multiplier.
The corresponding border rank uses the closure of sums of these
tensors. This is the Segre--Veronese convention of multidegree
$(4,\ldots,4)$ on $(\mathbb P^1)^n$. Each orbit of binary words
under the permutations within sites is indexed by the numbers
$\alpha_i$ of occurrences of the second symbol. We specify a tensor
by a sparse list of values at these indices. In particular specifying
one value at an index does not enumerate the words of that content.

\begin{theorem}\label{cost:local}
In this representation, testing the partially symmetric border
rank against a binary threshold is $\mathsf{PSPACE}$-hard, even
with only zero and one as word entries and with $\alpha_i\le2$
at every supported index. The ordinary border rank in $4n$ binary
slots gives the same conclusion. On the hard instances both ranks
equal the rank of the flattening that takes two slots from every
site on each side. The threshold problems are $\mathsf{PSPACE}$-complete
on this equality promise. These statements hold in every fixed
characteristic. In characteristic zero they also hold with ordinary
multihomogeneous coefficients of polynomial bit length.
\end{theorem}

\begin{proof}
Return to the idealized inverse system before homogeneous padding
and before adding the fresh pure power. Write $A$ for its algebra,
$h=2b$ for its length, $\lambda$ for the perfect functional, and
$t_1,\ldots,t_n$ for the images of the coordinate generators, with
the label coordinates included. The coefficient at $\alpha$ is
$\lambda(t^\alpha)$ in the contraction convention.
No coordinate in the inverse system occurs to exponent greater than
two. Indeed only a tape quadratic $Q_i$ can contribute a square,
the other tape factors in such a term avoid cell $i$, the extra
factors use disjoint alphabets, and each idealization label is
linear. In particular $t_i^3=0$ in $A$. Consequently the sparse
list in the theorem consists of that very same inverse system
placed at the indicated indices, with zeros elsewhere. The labels
separate distinct generators, so identical monomials in two
different list members do not cause any coefficient addition.

At site $i$ interpret the first and second basis vectors as $1$
and $t_i$ respectively. On either side of the flattening send a
binary word to the product of the indicated elements over the
$2n$ slots. Both resulting linear maps are onto $A$. In fact every
monomial in the generators with all exponents at most two can be
obtained, and all others vanish. The flattened matrix is the
pairing $\lambda(ab)$ pulled back by these two maps. It has rank
$h$, since either map is a surjection and its dual is an injection.
This is a lower bound on ordinary border rank.

To see the matching upper bound, vary the multiplication in a
smoothing of $A$ using the same fixed vectors $t_i$ and functional
$\lambda$ in a basis for the laws. Use the unit of the varying
algebra for the first symbol at each site. The entries of the tensor
of products depend regularly on the law near the special fibre,
since the unit is obtained by solving linear equations on a
nonsingular minor. In a split law write $\lambda$ as a sum of the
$h$ characters with scalar weights. A character $\varphi$ then
contributes the partially symmetric simple tensor with
$v_i=(1,\varphi(t_i))$ in each group. The specialization proves
the upper bound. It does not require that $t_i^3=0$ persist along
the smoothing.

Thus for the one-bit construction the rank is $2K-2\chi$, and
the threshold $2K-2$ gives the decision reduction. The flattening
has $2^{2n}$ rows and as many columns, with accessible entries, so
Lemma~\ref{cost:flat} applies. Over characteristic zero the ordinary
polynomial coefficient of
$\prod_i u_i^{4-\alpha_i}v_i^{\alpha_i}$ is the word entry times
$\prod_i\binom4{\alpha_i}$. These factors have polynomial aggregate
bit length, and the rational upper bound follows by clearing
denominators as in Proposition~\ref{cost:middle}.
\end{proof}

For the packed version the same argument gives rank $2(B+w)$.
Using Lemma~\ref{cost:incr} to make the baseline $2^{t-1}$ now
places the answer at rank $2^t+2w$ without the final one from
the irreducibility device. This calculation does not assert
absolute irreducibility of the multihomogeneous polynomial.
Indeed the exponent bound at each site implies a factor
$u_i^2$ for every $i$ in the ordinary polynomial description.
Also, local degree four leaves total degree $4n$ unbounded.

\subsection{What persists under powers}

Let $Y\in V_1\otimes\cdots\otimes V_d$ be nonzero. By
$Y^{\boxtimes l}$ we mean the tensor product of $l$ copies, with
the slots permuted to bring the $l$ copies of each $V_i$ together,
so that there are again $d$ slots. The $i$-th space is now
$V_i^{\otimes l}$. For a symmetric $Y$ the resulting tensor is
symmetric, since a permutation of the $d$ grouped slots acts by
the same permutation on every copy. If the original tensor has
partial symmetry within groups, the analogous symmetry is also
preserved.

For clarity let $\mathcal R$ stand for ordinary rank, symmetric
rank, or the corresponding partially symmetric rank on the spaces
where that convention is defined. Use scalar weights in the
symmetric conventions and write $\underline{\mathcal R}$ for
the corresponding border rank. The asymptotic rank in that
convention is
\[
 \lim_{l\longrightarrow\infty}
          \mathcal R(Y^{\boxtimes l})^{1/l}.
\]
For our tensors its existence follows directly from the bounds
below. The interpolation principle relating approximations to
large tensor powers goes back to Bini \cite{Bini}. We give a
coordinate-span proof which uses only the equality at a flattening,
even when no quantitative degeneration is specified.

\begin{theorem}\label{cost:powers}
Suppose $Y$ over an algebraically closed field has flattening rank
$r$ for some partition of its slots, and
$\underline{\mathcal R}(Y)=r$. Let $N=\prod_i\dim V_i$. Then for
every positive integer $l$,
\[
\begin{aligned}
 \underline{\mathcal R}(Y^{\boxtimes l})&=r^l,\\
 r^l\ \le\ \mathcal R(Y^{\boxtimes l})
 &\le \binom{N+l-1}{l}r^l .
\end{aligned}
\]
In particular its asymptotic rank equals $r$.
\end{theorem}

\begin{proof}
Use the same partition on the grouped slots. The matrix is the
$l$-fold Kronecker power of the original flattening up to permutations.
Its rank is $r^l$ by reducing the original matrix to a rectangular
identity and zeros. This gives the lower bound for both ranks.

Let $S$ be the set of tensors with $\mathcal R$ at most $r$.
For $Z\in S$, expanding a decomposition of $Z$ gives
$\mathcal R(Z^{\boxtimes l})\le r^l$. In the symmetric case, a
choice of one summand per copy gives, after regrouping,
\[
    \left(v_{i_1}\otimes\cdots\otimes v_{i_l}\right)^{\otimes d}
\]
with the product of their weights. This is a single symmetric
summand. The same reasoning applies separately within each group
for partial symmetry. The map $Z\mapsto Z^{\boxtimes l}$ is
polynomial. Therefore $Y^{\boxtimes l}$ belongs to the closure of
the images of $S$, proving the upper bound on border rank.

The linear span of these images is closed and has dimension at
most $\binom{N+l-1}{l}$. Indeed the polynomial map has coordinate
functions homogeneous of degree $l$ in $N$ scalar variables. By
collecting monomials the output is a linear combination of at
most this many fixed coefficient vectors. This count works in
every characteristic and does not divide by $l!$. Choose a basis
of the span among the images of $S$. The tensor $Y^{\boxtimes l}$
is a linear combination of the basis elements, each of rank at
most $r^l$. Subadditivity gives the asserted bound. For fixed $Y$
the binomial coefficient is polynomial in $l$, so taking $l$-th
roots proves the limit.
\end{proof}

On the sparse one-bit and packed instances the hypotheses hold
for ordinary and symmetric rank simultaneously. On the local-degree
instances they hold for ordinary and partially symmetric rank.
The interpolation estimate here is general. A controlled family
of approximants can give a smaller prefactor by using only the
single parameter of the family. The equality of asymptotic ranks
requires no bound uniform in $N$ on this prefactor.

\begin{corollary}\label{cost:asymptotic}
On the sparse polynomial inputs of Theorem~\ref{cost:main}, deciding
whether the asymptotic ordinary rank or the asymptotic symmetric
rank is at most a binary threshold is $\mathsf{PSPACE}$-hard.
Both tests are $\mathsf{PSPACE}$-complete on the promise
$\underline R_{\rm sym}(T)=m(P)$. The same holds for ordinary
asymptotic rank under just the ordinary equality promise.
Exact recovery on these promises has the function complexity of
Theorem~\ref{cost:word}.
\end{corollary}
\begin{proof}
On the respective promises the limit is the integer $m(P)$.
Use the reductions above unchanged and Proposition~\ref{cost:middle}
for membership.
\end{proof}

One may also pose a finite-power problem in which $l\ge1$ is given
in binary and only the base polynomial is listed. On the equality
promise comparison of the corresponding border rank with a binary
integer $B$ remains in polynomial space. Compute $r=m(P)$ and use
binary exponentiation, replacing every intermediate positive
integer $a$ by $\min(a,B+1)$. Truncation commutes with positive
integer multiplication followed by truncation. Thus the working
integers need only polynomially many bits, even if the exact answer
$r^l$ would take more than polynomial space to store. Hardness follows
already at $l=1$, or at any fixed $l$ by raising the threshold to
that power. In this formulation the grouped tensor is specified
implicitly by its base and exponent.

The estimates do not imply equality of exact rank and border rank
in the first power. Nor do they supply a polynomial-space test of
the flattening equality promise on arbitrary inputs. The promise
is established by the geometry of the reduction, while the
algorithm within that promise uses a matrix with a compact
entry description.

\section{A converse with one more slot}\label{sec:converse}

The proof of Theorem~\ref{rk:pair} used smoothability to produce
an upper bound. There is a useful converse for the algebra
carrying the perfect pairing. We give the argument to specify
which algebra is detected and how much degree it costs. It is
a version of recovering multiplication from a family of slices,
as in the algebra and tensor correspondence of \cite{BL,JLP}.

Over an algebraically closed field, call a law on a vector space
of dimension $h$ smoothable if it belongs to the closure of the
laws isomorphic to coordinatewise multiplication on $k^h$.
A basis is fixed in this definition, and changing it does not
affect the condition.

\begin{theorem}\label{conv:one}
Let $H$ be a commutative associative unital algebra of dimension
$h$ with a functional $\Lambda$ inducing a perfect multiplication
pairing. Suppose monomials of degree at most $a\ge1$ in
$y_1,\ldots,y_n$ span $H$. Put $y_0=1$. In degree $d\ge 2a+1$
form the symmetric tensor with entries
$\Lambda(y_{i_1}\cdots y_{i_d})$. The following are equivalent.
\begin{enumerate}
\item The algebra law of $H$ is smoothable.
\item The symmetric border rank is $h$.
\item The ordinary border rank is $h$.
\end{enumerate}
In the last condition it suffices to test ordinary border rank
after retaining a single middle letter, restricting each of two
blocks of $a$ slots to $h$ basis words, and setting any remaining
slots to the unit letter.
\end{theorem}

\begin{proof}
A smoothing of the law gives the symmetric upper bound exactly
as in Theorem~\ref{rk:pair}, keeping the elements and functional
fixed in a vector space basis. The two outer blocks give a
flattening of rank $h$, using units for the other slots. Hence
the first condition implies the next two, which in turn imply
the restricted test since grouping and linear maps preserve the
ordinary upper bound. The restricted unit slice has rank $h$.

Choose words with products $b_1,\ldots,b_h$ a basis, with $b_1=1$,
padding by the unit. Use the same basis on the two sides. Write
the slices of the resulting three-way tensor as
\[
 M_i=(\Lambda(b_jy_i b_l))_{j,l},\qquad
 N_i=M_0^{-1}M_i .
\]
Since $M_0$ is the Gram matrix of a perfect pairing, the $N_i$
are the matrices of multiplication by $y_i$ acting on columns.
Every basis element is a specified word in these operators when
applied to the vector $v$ of the unit.

Now vary the restricted tensor in the open set where $M_0$ is
invertible. On a sum of at most $h$ simple tensors the slices
have the form
\[
 M_i=P\,\operatorname{diag}(c_{1i},\ldots,c_{hi})\,Q^{\mathsf T}.
\]
Both side matrices are invertible and each $c_{j0}$ is nonzero.
Thus the $N_i$ are simultaneously diagonalizable. To pass to a
limit we need to recover a law without choosing diagonalizing
bases continuously.

For each $j$ let $B_j$ be the specified word for $b_j$ evaluated
in the varying $N_i$, in fixed order. Restrict further to the
open set where the columns $B_jv$ form an invertible matrix $S$.
At the desired tensor $S$ is the identity. Define a law on $k^h$
by the following regular formula in this open set:
\[
 x\cdot y=\left(\sum_j(S^{-1}x)_j B_j\right)y .
\]
At the desired tensor this is the original law. At a point with
a decomposition as above the $B_j$ lie in a conjugate of the
diagonal algebra. They are linearly independent by evaluation
at $v$, hence span that algebra. The map from this algebra to
columns given by evaluation at $v$ is an isomorphism of vector
spaces. The displayed law transports multiplication along that
map, because the operator corresponding to $x$ takes $v$ to
$x$. Consequently all decomposable points in the open set give
split laws. Regularity carries their relative closure into the
closure of the split laws. The restricted border rank assumption
places the desired tensor in that relative closure.
\end{proof}

Applied to the labeled list before adjoining the extra power,
this tests the smoothability of $A=C\oplus C^*$, with $a=D$.
It does not require a converse to Lemma~\ref{rk:smooth} for $C$.
For the tensor with the extra power, choose the unit as the
sum of the original unit letter and the extra letter. The other
generators include the extra idempotent. Degree $D$ still
spans by \eqref{un-q}. This gives the corresponding test for
$A\times k$. The extra middle slot in the proof supplies all
the multiplication operators. The hardness construction itself
already works without that slot because it provides a smoothing
directly.

\subsection{What is recovered from an equality witness}

There are two different reconstruction statements in the paper.
At degree $2D$ a minimum spanning scheme is forced by a kernel
in degree $D$. At degree $2D+1$ the normalized slices also
recover the law as a regular function on a neighborhood of the
restricted tensor. The second assertion explains why allowing
arbitrary factors in a limiting decomposition still imposes a
condition on a commutative algebra. The individual factors need
satisfy no symmetry equations. Only the invertible slice and
the basis of words are used on the open set.

Neither reconstruction is a polynomial-time algorithm in the
sparse input size. The matrices used to recover multiplication
have $h$ rows, and even choosing a basis of $h$ words can demand
exponential output. This difference is also visible in the
small example of Section~\ref{sec:models}. There the four words
of the affine algebra fit on one line. For $m$ tape cells just
the pure squarefree tape monomials already give $4^m$ words.

\section*{Disclosure}
AI systems assisted with proof development, literature review,
drafting and consistency checks. The text was primarily generated
with AI assistance. The proofs are mathematical arguments and
have not been formally verified.

\end{document}